\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Nowhere-zero vectors and small hyperplane covers over the five-element field},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\F}{\mathbb F}
\newcommand{\AJ}{\mathcal A}
\newcommand{\EX}{\mathcal E}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\spn}{\operatorname{span}}
\DeclareMathOperator{\GL}{GL}

\begin{document}
\title[Nowhere-zero vectors and small hyperplane covers]{Nowhere-zero vectors and small hyperplane covers over the five-element field}
\author{Nazeeh Abdul-Hadi}
\date{December 15, 2026}
\begin{abstract}
For every finite field $F$ of order at least four, every $n\le17$
and every $A\in\GL_n(F)$, some $x\in(F^\times)^n$ satisfies
$Ax\in(F^\times)^n$. Over $\F_5$ we also prove simultaneous
nonvanishing on two independent lists and one additional nonzero
form in rank at most fifteen. To treat the quotients in the proof
we exclude hyperplane covers with $2m+2$ normals in ranks three
through twelve and $2m+3$ normals in ranks five through eight, under
a sparsity condition on proper subspaces. We classify the rank-four
exception for the second assertion. The matrix argument forces
evaluation distance at least ten in order seventeen. An integer
certificate then requires at least 86 circuits of size five,
whereas quotient geometry allows at most 56.
\end{abstract}
\maketitle

\section{Introduction}

The Alon--Jaeger--Tarsi conjecture asks whether every invertible
linear map over a finite field of order at least four carries some
point of the coordinate torus into the same torus. A failure is
equivalent to a hyperplane cover whose normals are the union of two
bases. Identifying several normals in a quotient can increase the
excess of the number of labels over twice their rank. We control
these quotients by treating several families of covers together.

\begin{theorem}\label{main}
Let $F$ be a finite field of order at least four and let $0\le n\le17$.
For every $A\in\GL_n(F)$ there exists $x\in(F^\times)^n$ such that
$Ax\in(F^\times)^n$.
\end{theorem}

\begin{theorem}\label{extra}
Let $M$ be a finite list of nonzero vectors over $\F_5$, of rank
at most fifteen. If every sublist $X$ satisfies
$|X|\le2\rk X+1$, there is a linear functional nonzero on every
member of $M$.
\end{theorem}

\pagebreak
Call a list \emph{blocking} if it has no such functional.
Throughout, counts of labels include multiplicities.

\begin{theorem}\label{coversmain}
Suppose a blocking list of nonzero vectors spans $\F_5^m$ and
every proper subspace of dimension $r$ contains at most $2r$
labels. The list cannot have
\begin{enumerate}
\item $2m+2$ labels for $3\le m\le12$, or
\item $2m+3$ labels for $5\le m\le8$.
\end{enumerate}
In rank four the list with eleven labels is unique up to a change
of basis, scaling and permutation of the labels.
\end{theorem}

The exception consists of the ten differences of five variables,
taken modulo simultaneous translation, together with their sum.
A central step is to show that this list cannot arise by the
contractions required in the next rank. In higher ranks the values
of seven active forms give a partition into five classes. A count
of witnesses realizing these partitions supplies the distance
bound needed for a weight-enumerator argument.

\subsection{Prior work}
Alon and Tarsi \cite{AT} proved the conjecture for proper extension
fields. For primes $p\ge5$, Yu \cite{Yu} proved the range
$n<2^{p-2}$. The preprint of Zeng, Liu and Ratnavelu \cite{ZLR}
includes the endpoint. Nagy and Pach \cite{NP} proved the conjecture
for primes $p>61$ other than $79$. Their subsequent note \cite{NP2}
gives a sufficient group-ring identity conjecture. Peng and Wu
\cite{PW} give a Fourier proof for all primes at least $37$ and
a dimension bound $(2^p-2)/3$ for the affine problem. Wu and Peng
\cite{WP} improve the affine bound at five and seven to eleven and
forty-eight, respectively. Only $\F_5$ is needed for the new
dimensions in Theorem~\ref{main}.

Luo et al.\ \cite[Appendix F.3]{TCS} report a Lean proof through
dimension nine. The SII MathRSI team \cite{RSI} reports results
through thirteen, including the affine problem. An earlier part
of this project \cite{prior} obtained dimension fourteen using
changes of complementary bases. The present paper extends
\cite{fifteen} and includes its simultaneous induction, so the
argument can be read independently. The numerical inputs retained
from that work do not require an enumeration of basis exchanges.

\subsection{Organization}
Write $\AJ(t)$ for the matrix assertion over $\F_5$ through dimension
$t$, and $\EX(t)$ for the assertion about one additional label
through rank $t$. We first prove $\AJ(12)$ and $\EX(10)$ together.
A distance argument gives $\AJ(14)$. We rule out the first family
in Theorem~\ref{coversmain} through rank ten and deduce $\EX(12)$
and $\AJ(15)$. Sections~\ref{sec:exception} and~\ref{sec:three}
treat three surplus labels. Section~\ref{sec:larger} returns to
two surplus labels in rank eleven, one in rank thirteen, and
two bases in rank sixteen. Section~\ref{sec:seventeen} uses a bound
on the number of short circuits in a quotient to go one step further.
A three-block calculation gives $\EX(15)$ in Section~\ref{sec:e15}.
Section~\ref{sec:prime} gives a related
distance bound over larger primes.

\section{Lists, quotients and weight counts}

Throughout, lists consist of nonzero labels. A list $M$ spanning $E$ is \emph{blocking} if every functional on $E$
vanishes on at least one label. A \emph{witness} is a functional
nonzero on all labels. Repeated labels count with multiplicity.
We write $M(S)$ for the sublist in a subspace $S$ and put
\[
 \delta(S)=2\dim S-|M(S)|.
\]
Call $\delta$ the slack and $-\delta$ the surplus. We may always
restrict to the span of a list and extend functionals afterwards.
The girth is the size of a smallest circuit, that is, a minimal
dependent sublist.

By matroid union \cite{Edmonds}, every sublist has surplus at most
$e\ge0$ if and only if the list partitions into two independent lists
and at most $e$ further labels. Indeed the third matroid can be taken
uniform of rank $e$. Testing the condition on subspaces suffices.
For $e=0$ complete both lists to bases. In coordinates given by the
first basis, evaluation on the second is multiplication by an
invertible matrix. Conversely the coordinate forms and rows of $A$
are two bases, and a functional on their span is evaluation at a vector
$x$ by biduality. This proves the equivalence used for $\AJ$.

\begin{lemma}[Extension]\label{extension}
Suppose that $f$ witnesses $M(S)$ and the outside labels modulo $S$
have maximum surplus at most $e$. A witness extends to $M$ if
nonvanishing for lists of surplus at most $e$ holds in dimension
$\codim S+1$.
\end{lemma}
\begin{proof}
Choose a complement to $S$. On $s+u$ in this decomposition evaluate
$zf(s)+g(u)$, with $z$ and $g$ variable. Partition the projections of
the outside labels as above. Adjoin the form $z$ to both independent
lists of lifted forms. Each list remains independent by projection,
and the extra forms have nonzero linear parts on the complement.
A witness has $z\ne0$. Divide by $z$.
\end{proof}

The \emph{evaluation code} $C$ consists of the evaluations of all
functionals on $M$. Its dual $B$ consists of the relations on $M$,
so $d(B)$ is the girth. We use the elementary length bound for a
$k$-dimensional code with minimum distance $d$ over $\F_q$,
\begin{equation}\label{griesmer}
 N\ge \sum_{i=0}^{k-1}\left\lceil d/q^i\right\rceil .
\end{equation}
Indeed puncture on the support of a minimum word. The kernel has
dimension one by cancellation. In every other coset some shift by the
word has at most $\lfloor(q-1)d/q\rfloor$ nonzeros on its support,
by averaging. The residual distance is at least $\lceil d/q\rceil$,
and induction proves the bound.

\subsection{Exact inequalities}
Until Section~\ref{sec:prime} work over $\F_5$. Put
\[
 S_i(N)=\binom Ni4^i,\qquad
 K_i(a;N)=[z^i](1-z)^a(1+4z)^{N-a}.
\]
For blocks of lengths $N_\ell$, write $W_a,V_i$ for the counts in
$C,B$ of the indicated block weights. If $\dim C=t$, the split
MacWilliams identity \cite{Mac} is
\begin{equation}\label{mac}
 5^t V_i=\sum_a W_a\prod_\ell K_{i_\ell}(a_\ell;N_\ell).
\end{equation}
To see this, sum a nontrivial additive character of the scalar product
against $C$. The sum equals $5^t$ on $B$ and zero elsewhere.
Summing over the words of block weights $i$ gives a factor $4$ at
each selected zero coordinate and $-1$ at each selected nonzero one.

For clarity, a certificate for linear equalities $Pz=b$ with
$l\le z\le u$ consists of an integer vector $y$ and an integer $s>0$.
For a target $c^{\mathsf T}z$, put $r=sc-P^{\mathsf T}y$. We use
\begin{equation}\label{dual}
 s c^{\mathsf T}z\ \ge\ y^{\mathsf T}b+
 \sum_i\min\{r_i l_i,r_i u_i\}.
\end{equation}
This follows by substitution. Counts lie between zero and the smaller
of the code size and the ambient shell size, unless a larger upper
bound is specified. The zero word has count one. Distances give fixed
zeros. For a contradiction one may also fix the full-weight count to
zero. Each computational bound below is an integer calculation using
\eqref{dual} or a nonnegative linear combination of inequalities.
We give conservative lower bounds in the text. The ancillary verifier
prints the exact numerators and denominators.

\section{Two simultaneous inductions}\label{sec:base}

Consider either a first matrix failure in rank $t$ or a first failure
of $\EX$ in rank $t$ with $\AJ(t)$ known. Write $b=0,1$ respectively.
In the matrix case take the two bases. In the second case some sublist
has surplus one. Choose an inclusion-minimal such sublist. It contains
every label in its span, and the outside projections have maximum
surplus zero by adding back this sublist. If its span were proper,
Lemma~\ref{extension} and the lower-rank assertion would solve the
problem. Thus we have $2t+b$ labels. For $b=1$ every proper sublist
partitions into two independent lists, so each deletion leaves two
bases. Ranks at most two are immediate since there are six projective
directions in rank two and at most five labels.

\begin{lemma}\label{proper}
In either case every proper subspace of rank $r\ge2$ has slack at
least two. The girth is at least five.
\end{lemma}
\begin{proof}
Suppose the slack in $S$ is zero or one. For $b=1$ delete a local
label in the former case and an outside label in the latter.
For $b=0$ delete nothing. When the local labels of the resulting
bases have sizes $r,r$, solve locally and apply Lemma~\ref{extension}
with $e=0$. Otherwise the local sizes are $r,r-1$.
Put $k=t-r$. The $k+1$ outside labels of the deficient color have
one relation after projection. Its lift $h$ belongs to $S$ and is
independent of the $r-1$ local labels of that color by independence
upstairs. Add $h$ to that local color. Solve the two local bases,
retaining any deleted local label as an extra form. For the outside
problem homogenize as in Lemma~\ref{extension}. The full local color
gives a basis after adjoining $z$. The deficient color already gives
a basis since its projected relation yields $zf(h)$ with $f(h)\ne0$.
Retain any deleted outside label as an extra form. Both ranks $r,k+1$
are smaller than $t$. This proves the slack assertion.

For $t\ge3$ the rank-two bound excludes parallel labels and triangles
(use a third direction in the parallel case). For a four-circuit
intersect the spans of two disjoint pairs to obtain a line $D$
containing no label. In $E/D$ each pair becomes proportional. Merge
each pair to one label. The total surplus is still $b$, and the
proper surplus is at most zero by the slack bound on preimages
strictly containing $D$. A witness in smaller rank lifts.
\end{proof}

\begin{lemma}\label{sixweight}
Suppose the inactive labels in the following argument can be solved with
one additional nonzero form in rank $t-2$. Then $d(C)\ge7$.
For $b=0$ it suffices to know $\EX(t-2)$ and for $b=1$ this is
available by induction.
\end{lemma}
\begin{proof}
For a direction $v\in E^*$ let $H=\ker v$. Labels in $H$ are
inactive. Normalize the others to have value one on $v$. At weight
at most four solve the inactive list by $\AJ(t-1)$, then shift the
extension by a multiple of $v$ to avoid at most four values.

For weight five or six identify an active pair $a,b'$ by contracting
$D=\langle a-b'\rangle$ inside $H$. No inactive label is lost by
girth. The inactive list in $H/D$ has maximum surplus zero by
Lemma~\ref{proper}. At weight five there are at most four values left.
At weight six let $T$ be the sum of the normalized active labels.
Choose the pair with affine line missing $T$, possible by the three
sides of an independent triple. Since $v(T)=1$, the form $T-a$ lies
in $H$ and is nonzero modulo $D$. Require a witness also on this
form. The five values after merging have nonzero sum and hence cannot
exhaust $\F_5$. A shift completes the witness.
\end{proof}

\subsection{The weight systems for two bases and for one extra label}
For a graph of an invertible matrix, average its two-block array with
its transpose and do the same for the dual. These symmetric arrays,
still denoted by $W,V$, satisfy \eqref{mac}. Every row $i$ sums to
$S_i(t)$ in either array because both projections are bijective.
On either axis only the origin occurs.

For $b=1$ use either ordinary weights or blocks of sizes $t,t+1$,
placing the deleted label back into the second basis. Its unique
relation has weight $\rho$ between five and $t+1$. The primal
margins are $S_i(t)$ and
\[
 \frac{S_j(t+1)+4K_j(\rho;t+1)}{5}
\]
by \eqref{mac} for a hyperplane. The dual margins are $5S_i(t)$ and
$S_j(t+1)$. The only nonzero axis cell besides the origins is
$V_{0,\rho}=4$. For ordinary weights use the two code sizes as sums.

\pagebreak
\begin{proposition}\label{base}
Both $\AJ(12)$ and $\EX(10)$ hold.
\end{proposition}
\begin{proof}
Increase $t$ from three to twelve, proving $\AJ(t)$ first and then
$\EX(t)$ if $t\le10$. Lemmas~\ref{proper} and \ref{sixweight}
apply since the matrix step needs at most $\EX(10)$ from earlier
steps. In the matrix case a coordinate vector rules out $t\le5$.
For $6\le t\le12$ impose $W_{t,t}=0$. After fixed cells are moved
to the right, the seven combinations in \texttt{split\_multipliers.json}
give nonnegative coefficients on every free count and negative
right sides. The signs are checked by \texttt{split\_certificate.py}.

In the extra-label step, \eqref{griesmer} with $d=7$ rules out
$t\le5$. At ranks six through nine the ordinary system gives
full-weight counts greater than $507,1751,5114,8881$, respectively.
In rank ten use the split system just described for $\rho=5,\ldots,11$.
The smallest of the seven lower bounds exceeds $4555$.
These calculations use \texttt{ten\_cover.py} with scale $10^{32}$.
Each contradicts blocking, completing the induction.
\end{proof}

\section{A stronger distance bound for matrices}\label{sec:graph}

\begin{lemma}\label{uniform}
In a least matrix failure of order $n>4$ no six labels have rank four.
\end{lemma}
\begin{proof}
By Lemma~\ref{proper} any four of the six are independent. We may
arrange that each basis contains three. Indeed if the split is four
against two, take the four as input coordinates $I$ and the two as
outputs $J$. The rows in $J$ vanish outside $I$. Writing $B=A^{-1}$,
if no exchange between $j\in I$ and $i\notin J$ were possible, all
such $A_{ij}B_{ji}$ would vanish by the two basis replacement tests.
Summing the diagonal entries of $BA$ over $I$ and those of $AB$ over
$J$ would give $4=2$ in the field.

The two triple spans meet in a plane containing none of the six
labels. Quotient by this plane and merge each triple to one direction.
Each color still spans and has $n-2$ labels, so both are bases.
A witness lifts.
\end{proof}

\begin{lemma}\label{flat}
In a least matrix failure of order $n\ge13$, suppose
$\EX(n-4)$ holds. Every proper subspace of dimension at least three
has slack at least three. Moreover $d(C)\ge8$.
\end{lemma}
\begin{proof}
Ranks three and four follow from girth and Lemma~\ref{uniform}.
Suppose a proper $S$ of rank $r\ge5$ contains $2r-2$ labels. Put
$k=n-r$. The $2k+2$ outside labels span a space meeting $S$
nontrivially, since the union of the two bases has at most twice
its rank in every sublist. Choose a nonzero $h$ in the intersection.
The local list with $h$ added partitions into two independent lists
by Lemma~\ref{proper} and simplicity. Choose a local witness $f$.
Contract $D=\ker f$ inside $S$ and merge the local labels to one.

This gives rank $k+1$ and total surplus one. For a proper preimage
$F$ containing $S$ the new surplus is $1-\delta(F)$. Otherwise
$F\cap S=D$. If $F+S$ is proper, adding $S$ gains one dimension and
at least $2r-2$ labels. Thus the new surplus
$2r-2-\delta(F)$ is at most $2-\delta(F+S)\le0$.
If $F+S=E$, the hyperplane $F$ misses some outside label, since
otherwise $h\in D$. So the surplus is at most one. As $k+1\le n-4$,
the quotient is solvable.

Weight at most five is excluded as in Lemma~\ref{sixweight}.
At weight six that proof needs one extra form in rank $n-2$.
Here is how to dispense with it. In $H/D$ any nonzero subspace
with preimage $F$ of rank at least three has inactive surplus
$2-\delta(F)\le-1$. In rank two, $F$ contains the difference of
the active pair. If $F$ contained two inactive labels, those two and
the active pair would lie in rank three, contrary to girth.
Thus adjoining the extra form still leaves two independent lists.

For weight seven let $T$ be the sum of the normalized active labels.
Choose a triple $a,b,c$ whose affine plane misses $T/2$ by taking
one of the four faces of an independent quadruple. In $H$ contract
$D=\spn(a-b,b-c)$. Girth excludes inactive labels in $D$, and
$h=T-a-b$ is nonzero modulo $D$. For $D\subseteq F\subsetneq H$,
adjoining $a$ gains one dimension and at least three labels.
Thus $\delta(F)\ge4$. The inactive list modulo $D$ has proper
surplus at most zero. Adjoining $h$ gives $2(n-3)$ labels in rank
at most $n-3$, with surplus at most one on every subspace.
Any positive surplus occurs on a proper subspace of dimension at most
$n-4$. Solve there by $\EX(n-4)$ and extend by
Lemma~\ref{extension} with $e=0$. In the absence of positive surplus
use $\AJ(n-3)$ directly. Counting the equal triple once, the five
active values sum to the nonzero evaluation of $h$. Shift as before.
\end{proof}

\subsection{Column pairs}
For a pair of columns count the zero rows by $z$, the two single-entry
classes by $s,t$, and the four mixed classes by $r_1,\ldots,r_4$
according to their cancellation ratios. Sort $s,t$ and the four
$r$'s separately. A profile $h=(z,s,t,r_1,\ldots,r_4)$ has endpoint
weights $n-z-s,n-z-t$ and mixed weights $n-z-r_i$. Write $E_h(j)$
and $M_h(j)$ for their respective multiplicities at $j$.
For $Z=W$ average the profile counts $P_h$ over $A,A^{-1}$.
For $Z=V$ use their transposes, since global signs do not affect
weights. Counting nonzero scalar multiples gives
\begin{equation}\label{profile}
 (n-1)Z_{1j}=4\sum_h P_h E_h(j),\qquad
 Z_{2j}=4\sum_h P_h M_h(j).
\end{equation}
Every profile variable lies in $[0,\binom n2]$. For distance $d$ the
endpoint weights must be at least $d-1$ and the mixed weights at least
$d-2$. In the dual, $n-z\ge5$, since otherwise the two independent
relations are supported on at most six labels, contrary to girth and
Lemma~\ref{uniform}.

For $n\ge14$ add the following equations. Classify each two-by-two
submatrix by its sorted row weights, sorted column weights and
nonsingularity. A profile determines the inventory of these types.
For two distinct row classes of sizes $u,v$ count $uv$ choices,
and within a single class count $\binom u2$. For nonsingularity
one only needs two nonzero, distinct projective directions.
Summing over column pairs counts each block once. Transposition
therefore interchanges the row and column inventories of the two sides.

\begin{proposition}\label{graphs}
Assume the hypotheses of Lemma~\ref{flat}. The bounds in
Table~\ref{bounds} hold for the indicated necessary systems. In
particular $\AJ(14)$ holds.
\end{proposition}

\begin{table}[ht]
\caption{Strict lower bounds for the matrix systems. At orders 15 and
16 the full-support count is fixed to zero.}\label{bounds}
\centering
\begin{tabular}{clrr}
\toprule
$n$ & Target & Lower bound & Scale\\
\midrule
13 & $W_{13,13}$ & $62797$ & $10^{15}$\\
14 & $W_{14,14}$ & $34269$ & $10^{15}$\\
15 & $V_{1,4}+V_{2,3}$ & $107$ & $10^{20}$\\
15 & $V_{2,3}$ & $85$ & $10^{20}$\\
16 & $\sum_{i+j=5} V_{ij}$ & $6$ & $10^{40}$\\
16 & $\sum_{5\le i+j\le6} V_{ij}$ & $24$ & $10^{40}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Apply \eqref{dual} with the two sets of row sums, the upper triangle
of \eqref{mac} with $5^n V$ on the positive side, then
\eqref{profile} with the profile terms positive, and finally the
inventory differences when used. Counts in a symmetric cell are
bounded by the smaller row sum. The function \texttt{graph} in
\texttt{paper\_check.py} enumerates the sorted weak compositions of
$n$ into seven parts, applies the distance tests with $d=8,5$ and
computes the six bounds. For example the first two lower numerators
are $62797334557149709384$ and $34269101925107200608$.
Apply the lemma successively at thirteen and fourteen using
Proposition~\ref{base}. A positive full-weight count contradicts
failure at each step.
\end{proof}

\section{Lists with two more labels than twice the rank}\label{sec:covers}

Call a blocking list of rank $3\le m\le10$ a \emph{cover} in this
section if it has $2m+2$ nonzero labels and all proper subspaces have
nonpositive surplus. Suppose such a list exists and choose $m$ least.

\begin{lemma}\label{minimum}
A blocking list of nonzero labels of maximum and total surplus two in rank at most ten
has a sublist which is a cover, provided no subspace of rank one or
two attains surplus two.
\end{lemma}
\begin{proof}
Choose a subspace of minimum dimension attaining surplus two.
Its labels span it and must block, since the outside projections
have maximum surplus zero and Lemma~\ref{extension} applies.
Every proper subspace inside it has surplus at most one. If one has
surplus one, solve its local list by $\EX(10)$. The remaining
projections have maximum surplus one by adding back the subspace,
so Lemma~\ref{extension} with $e=1$ applies. All dimensions needed
are at most ten. This contradiction proves the lemma.
\end{proof}

\begin{lemma}\label{density}
The least cover has girth at least five, proper slack at least two
in ranks at least two, and evaluation distance at least seven.
Moreover $m\in\{9,10\}$.
\end{lemma}
\begin{proof}
Every deletion is solvable by $\EX(10)$, so the list is simple.
Let $S$ be a proper subspace of rank $r\ge2$ with slack $d=0$ or $1$,
and put $k=m-r$. The $2k+2+d$ outside labels span a space meeting
$S$ nontrivially by the proper surplus bound. Choose a nonzero $h$
in the intersection. Use $\EX(10)$ on the local labels with $h$
added, contract the kernel of the solution in $S$ and merge the local
labels to one. The new rank is $k+1$ and the total surplus is $1+d$.

For a proper preimage $F$ containing $S$ the surplus becomes
$d-1-\delta(F)$. Otherwise $F\cap S$ is the contracted kernel.
When $F+S$ is proper the new surplus is at most $d-\delta(F+S)$
by counting the local labels added in one dimension. If $F+S$ is
full, $F$ is a hyperplane missing at least one outside label by the
choice of $h$, so the surplus is at most $1+d$.
For $d=0$ this contradicts $\EX(10)$. Every nonzero proper subspace
therefore has positive slack.

This excludes $m=3$ directly. Eight distinct points would meet every
line of the projective plane of order five with at most three on a
line. A three-point line exists since only six lines pass through a
given point. Take it as the line at infinity. For each of the three
missing directions the five remaining affine points must meet all
five parallel lines. They thus determine at most three directions.
If three are collinear a fourth outside their line gives three new
directions besides theirs. Otherwise each direction accounts for
at most two pairs, too few to cover ten pairs.

For a triangle contract a line in its span avoiding its three labels
and merge the three. In the absence of triangles a four-circuit can
be compressed in pairs as in Lemma~\ref{proper}. Either quotient has
rank $m-1\ge3$, total surplus two and proper surplus at most one by
positive slack. Lemma~\ref{minimum} contradicts minimality.

Positive slack gives evaluation distance at least five. At weight
five contract the difference of an active pair. Girth prevents loops
and the inactive list has surplus at most one after contraction by
positive slack. Apply $\EX(10)$ and shift, excluding weight five.
For $d=1$ in the preceding subspace argument the annihilator of $S$
is a $k$-dimensional code supported on $2k+3$ labels. Distance six
and \eqref{griesmer} imply $k\ge3$. Only hyperplanes of the quotient
can have proper surplus two, so Lemma~\ref{minimum} again contradicts
minimality. This gives slack two. The weight-six proof of
Lemma~\ref{sixweight} now applies.

For $m=4$ the dual has dimension six and length ten. Radius-two
balls of size $1+40+720>5^4$ cannot be disjoint. For $m=5,6,7,8$
the ordinary system \eqref{mac} with code sizes $5^m,5^{m+2}$ and
dual distance five gives full-weight lower bounds strictly greater
than $50,196,185,1295$, respectively. The first three use only
distance six on the primal side. The scale is $10^{25}$ in
\texttt{check\_terminal.py}. This leaves nine and ten.
\end{proof}

\subsection{Two small dense flats}

A useful quotient construction is the following. Let the labels in
$S$ be partitioned into groups. If for each group there is a local
evaluation supported precisely on that group, contract the common
kernel $D$ in $S$ of these evaluations. In $S/D$ each group becomes
one nonzero direction, and those directions are independent.
Keep one representative per group. All outside labels survive, and
any witness lifts. To recognize the permitted local evaluations, take
a matrix whose rows form a basis of the dependencies on the local
labels. Its nullspace is exactly the local evaluation space.

\begin{lemma}\label{smallflat}
The least cover contains neither six labels of rank four nor eight
labels of rank five.
\end{lemma}
\begin{proof}
In the first case let $S$ be their span. It contains exactly six
labels by slack two. Any four are independent. Partition into two
triples, contract the plane $D$ common to their spans and merge within
each triple. The quotient has rank $m-2$ and total surplus two. For
a proper preimage $F$ the surplus is at most $4-\delta(F)\le2$.
Equality requires $\delta(F)=2$ and no local label in $F$.
Adjoining $S$ gains at most two dimensions and adds six labels,
so $F+S$ must be the whole space. For $c=\codim F\le2$ its
annihilator is supported on $2c+4$ labels. This contradicts
\eqref{griesmer}, which requires seven or nine. Apply
Lemma~\ref{minimum}.

Now suppose $S$ contains eight labels in rank five, necessarily all
its labels. A generator of their three-dimensional relation space
gives eight columns in the projective plane, no four collinear by
girth. A zero column would leave seven labels in rank four. If two
columns were proportional, choose two different projective lines
through the repeated point each containing another column. They each
contain precisely three positions. The two corresponding weight-five
relations have four common support positions, giving six labels
in rank four. Thus the points are distinct.

They partition into two quadruples with no three collinear in either.
Here is a finite verification. Choose three noncollinear points. The
union of the three sides contains at most six points of the set, so
we can extend to a projective frame. Normalize it to the three unit
points and $(1,1,1)$. For each of the $\binom{27}{4}=17550$
completions, count positions on each of the 31 lines by dot products.
For each surviving set test the 35 partitions fixing the first point
in the first part. Reject a partition if a collinear triple lies in
one part. The program \texttt{arc.py} finds 6690 sets surviving the
line bound and between four and nineteen valid partitions per set.

Each quadruple has a full-support relation on its generator columns.
The quotient construction therefore gives two independent groups
with $\dim D=3$, rank $m-3$ and surplus two. For a proper preimage
$F$ let $k$ be the number of groups it contains and put
$z=\dim(F\cap S)-3\ge k$. If the new surplus $u$ is at least two,
\[
 u=6-\delta(F)-3k,\qquad
 \delta(F+S)\le 2+k-2z-u\le0.
\]
Indeed adjoining $S$ adds at least $8-4k$ labels in $2-z$ dimensions.
Hence $F+S=E$ and $c=\codim F=2-z$. If $k\ge1$ then $c\le1$
and $\delta(F)\le1$, contrary to distance seven. For $k=0$ all
eight labels are outside $F$ and the complement has at most $2c+6$
labels. If $c=2$ then $F\cap S=D$. A functional supported locally
on one group and extended by zero on $F$ has weight at most six.
If $c=1$, the complement has exactly eight labels and $u=2$.
Thus only hyperplanes can attain proper surplus two and none exceeds
it. Lemma~\ref{minimum} contradicts minimality.
\end{proof}

\begin{lemma}\label{eight}
The evaluation distance of the least cover is at least eight.
\end{lemma}
\begin{proof}
Repeat the weight-seven construction in Lemma~\ref{flat}, with the
same $H,D,h$. It gives a blocking list in dimension $m-3$ of length
$2(m-3)+2$, since otherwise a witness on the inactive labels and $h$
allows a shift. The weaker slack bound now gives $\delta(F)\ge3$
for $D\subseteq F\subsetneq H$. The resulting surplus is at most
$4+1-3=2$. In particular the list spans.
Equality in rank one or two would require at least three or five
inactive labels, respectively, in $F$. Adjoining the active triple
gives six in rank four or eight in rank five, excluded by
Lemma~\ref{smallflat}. Apply Lemma~\ref{minimum} in rank $m-3$.
\end{proof}

\section{Seven local coordinates}\label{sec:seven}

For $m=9,10$ use ordinary weights, with lengths $2m+2$ and distances
eight and five. Apply \eqref{dual} to \eqref{mac} with the primal sum
on the positive side, using code sizes as upper bounds. With scale
$10^{32}$ the two certificates in \texttt{check\_distance.py} give
\begin{align}
 m=9&:\quad W_{20}>6055,\label{nine}\\
 m=10,\ W_{22}=0&:\quad V_5>651.\label{ten}
\end{align}
The first contradicts coverage. The second requires at least 163
five-circuits, since a support of minimum weight gives exactly four
nonzero scalar multiples. There are at least $163\binom53=1630$
triple incidences but only $\binom{22}3=1540$ triples. Two circuits
meet in exactly three labels, since four common labels would violate
Lemma~\ref{smallflat}.

\begin{lemma}\label{overlap}
The union of these two circuits is a closed set of seven labels of
rank five. The supported relations form a plane $L$ with generator
columns of projective multiplicities $2,2,2,1$.
\end{lemma}
\begin{proof}
The rank and closure follow from the two independent relations and
Lemma~\ref{smallflat}. In the matrix with these two relations as rows,
the two exclusive pairs $P,Q$ give the coordinate directions. All
columns on the common triple $R$ have both entries nonzero. They
cannot all be proportional, since a combination would have weight
at most four.

Suppose their three directions are distinct. Each of $P,Q,R$ then
admits a full-support dependence of its generator columns. The
construction preceding Lemma~\ref{smallflat} contracts a plane $D$
in the rank-five span $S$, replacing seven labels by three, hence
preserving total surplus two. A proper preimage $F$ with quotient
surplus at least two must have slack two and contain no group, since
the surplus before merging is $4-\delta(F)$. Adjoining $S$ adds
seven labels in at most three dimensions. Hence $F+S=E$, and
$c=\codim F\le3$. The complement has $2c+4$ labels, so
\eqref{griesmer} excludes $c=1,2$. For $c=3$ we have $F\cap S=D$
and at most three nonlocal labels outside $F$. A functional supported
locally on $P$ and extended by zero on $F$ has weight at most five.
Lemma~\ref{minimum} now contradicts minimality. Exactly two columns
on $R$ must therefore agree projectively.
\end{proof}

\begin{proposition}\label{nocover}
There is no cover in the sense of Section~\ref{sec:covers}.
\end{proposition}
\begin{proof}
By a change of basis of $L$, coordinate scalings and permutations,
take the two rows to be
\[
 (1,1,0,0,1,1,1),\qquad (0,0,1,1,1,1,s),\qquad s\in\{2,3,4\}.
\]
The local weight histogram is $H=(1,0,0,0,0,12,4,8)$. Split the
coordinates into these seven and the other fifteen. The projection
of $C$ onto the first block is $L^\perp$ with multiplicity $5^5$.
The projection of $B$ onto this block is surjective with multiplicity
$5^5$, since $C$ has no nonzero word supported there.

Project $B$ instead onto the last fifteen coordinates. Its image has
dimension $12-2=10$. For each word in this image the local extensions
are precisely one coset of $L$. Let $N_{j,h}$ count outside words of
weight $j$ whose cosets have weight histogram $h$. The zero outside
word has coset $L$. No outside word has weight one by closure in
Lemma~\ref{overlap}. For $j\ge2$, $h_i=0$ when $i+j<5$.
To enumerate the possibilities, zero the first and third entries of
a coset representative by subtracting the two rows. For each of the
$5^5$ remaining choices add all 25 row combinations and record their
weights. The three slopes give the same 29 histograms. Taking their
union would suffice.

Write $W_{ab}$ for the primal split counts, without symmetrization.
Equations \eqref{mac} become
\begin{equation}\label{split}
 \sum_{a,b} K_i(a;7)K_j(b;15)W_{ab}
   -5^{10}\sum_h h_i N_{j,h}=0.
\end{equation}
The local margins and the zero coset give
\begin{align*}
 \sum_b W_{ib} &=5^3\sum_a H_a K_i(a;7),\\
 \sum_{j,h}h_iN_{j,h} &=5^5 S_i(7),\qquad N_{0,H}=1.
\end{align*}
For the first margin use \eqref{mac} on $L$ and multiply by $5^5$.
The multiplier list \texttt{split10-7.json} follows the 128 rows
of \eqref{split} in lexicographic order, then the eight primal and
eight dual margins, then the last equality. Use $[0,5^{10}]$ for
every retained variable, including $N_{0,H}$ after pricing its
equality, except that $W_{00}=1$ and $W_{ab}=0$ for $1\le a+b<8$.
Formula \eqref{dual} gives
\[
 10^{35} W_{7,15}\ge
 235265250854102736018135680650946155762 .
\]
This contradicts blocking.
\end{proof}

\pagebreak
\section{From short relations back to the matrix problem}

\begin{proposition}\label{uptotwelve}
The assertion $\EX(12)$ holds.
\end{proposition}
\begin{proof}
By Proposition~\ref{base}, a first failure has rank $t=11$ or $12$
if one exists. Proposition~\ref{graphs} supplies $\AJ(t)$.
The reductions of Section~\ref{sec:base} give length $2t+1$,
evaluation distance at least seven, girth at least five, and proper
slack at least two in ranks at least two.

In rank eleven the ordinary system of Section~\ref{sec:base} with
no full-support word gives $V_5>234$. In rank twelve use the
$12+13$ split with $W_{12,13}=0$. For each $\rho=5,\ldots,13$
it gives $\sum_{5\le i+j\le6} V_{ij}>171$. The function
\texttt{short} implements \eqref{dual} at scales $10^{30}$ and
$10^{32}$, respectively. Thus there is a five-circuit or, in its
absence, a six-circuit.

There are no six labels in rank four. Otherwise choose two triples
of such labels and contract as in Lemma~\ref{smallflat}. The total
surplus is now one. Proper surplus two would again require slack two
and no local group. The same argument forces codimension $c\le2$
with complement size $2c+3$, impossible by \eqref{griesmer}.
Hence $\EX(t-2)$ solves the quotient.

If there is a five-circuit, normalize its unique relation to have
coefficients one. Map its span to two independent axes by sending
two labels to $u,-u$ and the other three to $v,v,-2v$. This respects
the relation, so its kernel has dimension two. The circuit span
contains no further label by the preceding paragraph. In the absence
of a five-circuit use a six-circuit instead. Its rank-five span cannot
contain seven labels. Two independent relations would give a
two-row generator with seven columns, two of which lie in a common
one-dimensional subspace of $\F_5^2$. A combination vanishing on
both has weight at most five. Normalize the circuit as before and
send three pairs to opposite vectors on three independent axes,
again with kernel dimension two.

Quotient by the chosen kernel and merge within each group. Both
constructions give a blocking list of rank $t-2$ and total surplus
two. Every proper nonzero subspace has surplus at most two by the
slack bound on its preimage. Equality in rank one or two would put
at least four labels in rank three or six in rank four before
merging. These are impossible. Lemma~\ref{minimum} and
Proposition~\ref{nocover} give the contradiction.
\end{proof}

\begin{proposition}\label{uptofifteen}
The assertion $\AJ(15)$ holds.
\end{proposition}
\begin{proof}
It remains to treat $n=15$ over $\F_5$. Suppose there is a failure.
Proposition~\ref{uptotwelve} supplies the hypothesis of Lemma~\ref{flat}.
By Table~\ref{bounds} there are at least 54 five-circuits, at least
43 of them split two against three. Indeed these counts are
$(V_{1,4}+V_{2,3})/2$ and $V_{2,3}/2$ after averaging orientations
and dividing by the four scalars. The mixed circuits account for at
least $43\cdot6>225$ cross-pair incidences. Two share a pair.

Compress one circuit by the pair and triple map in the preceding
proof, using the shared pair. Lemma~\ref{uniform} ensures no outside
label is lost. This gives 27 labels in rank thirteen with maximum
surplus one by slack three on proper preimages of rank at least three.
It still blocks. The second circuit yields a relation of size at most
four since its shared pair has merged and at least one label outside
the first circuit retains its coefficient. But this would be a first
failure of $\EX$ in rank thirteen, and Lemma~\ref{proper} applies
since $\AJ(13)$ holds. This contradiction completes the proof.
\end{proof}

\section{The exceptional list in rank four}\label{sec:exception}

For $b=2,3$ write $\mathcal C_b(m)$ for the class of blocking
lists of $2m+b$ nonzero labels spanning a space of dimension $m$
over $\F_5$, with nonpositive surplus on every proper subspace.
Thus the covers of Section~\ref{sec:covers} are the members of
$\mathcal C_2(m)$ in its stated range. Our next aim is to prove
\begin{equation}\label{threegoal}
  \mathcal C_3(m)=\varnothing\qquad(5\le m\le8).
\end{equation}
The lower endpoint matters. Take $x_1,\dots,x_4$ as independent
variables, put $x_5=0$, and consider the eleven forms
\begin{equation}\label{K}
 x_i-x_j\quad(1\le i<j\le5),\qquad \sum_{i=1}^5 x_i.
\end{equation}
Nonvanishing of the first ten forces the five values to exhaust the
field, so their sum is zero. Call the differences the edges and the sum
the special label. Equivalently we may work modulo common translation
of the five variables. In particular every permutation of the five
indices preserves this projective configuration.

\begin{lemma}\label{affine}
Suppose eight affine lines cover $\F_5^2$, with at most two in each
direction, counted with multiplicity. Exactly two directions occur
twice, and the other four lines are concurrent.
\end{lemma}
\begin{proof}
Take coordinates in which two doubled directions have equations
$X=\text{constant}$ and $Y=\text{constant}$. Write the other four
factors as $X-aY-c$, with $a\ne0$. The product of all eight equations
vanishes identically as a function. On reducing modulo $X^5-X,Y^5-Y$
the result is zero, by univariate interpolation twice. Since a reduction
lowers degree by four, the coefficient of $X^4Y^4$ was already zero.
It is the second elementary symmetric function of the four slopes $a$.
For two doubled slopes $a,b$ it equals $a^2-ab+b^2\ne0$.
Replacing one slope $d$ in $\F_5^\times$ by a different slope $a$
gives $d(d-a)\ne0$. Hence the four slopes are distinct.

Likewise the coefficients of $X^4Y^3$ and $X^3Y^4$ vanish. The two
pairs of parallel lines make no contribution, since the leading
product of the other four is $X^4-Y^4$. Dividing this polynomial by
$X-aY$ gives $\sum_{k=0}^3 a^k X^{3-k}Y^k$. It follows that
$\sum a c_a=\sum a^2 c_a=0$. These two independent conditions say
precisely that $c_a$ is an affine linear function of $a$, proving
concurrence.
\end{proof}

\begin{lemma}\label{model}
Up to linear equivalence, scaling and permutation of labels,
$\mathcal C_3(4)$ consists of \eqref{K}. It has five planes
(projective dimension two) containing six points each. Each edge
belongs to three such planes, any two edges share one or more, and
the special label belongs to none.
\end{lemma}
\begin{proof}
The model is simple. A hyperplane in the form space selects the
differences within equal-value classes of a nonconstant assignment
of the five variables, and the sum label when the sum is zero. The
maximum is six, attained precisely for classes of sizes four and one.
This gives the plane incidences. Three edges span at least a plane
unless they form a triangle. A triangle spans just the three edge
directions of its index triple among the listed labels, as is seen in
the zero-sum subspace of $\F_5^5$. In particular no line contains four
points. These facts verify the proper surplus condition.

Conversely take any member of $\mathcal C_3(4)$. It is simple since
any deletion has a witness by Proposition~\ref{nocover} and
Lemma~\ref{minimum}.
Suppose that four points are on a projective line with vector span
$S$. The seven outside labels project to rank two with at most two
per direction, by the plane bound. For every local witness on $S$ the
outside equations for extending it must cover the affine plane.
Duplicate any line in a singleton direction. Lemma~\ref{affine}
shows that originally there was one doubled direction and five
singletons, any four of the latter concurrent. Thus all five are
concurrent. Every projected relation among these five lifts to a
vector in $S$ killed by every local witness. As there are two
independent local witnesses, every such lift vanishes. The five labels
would have rank two, a contradiction.

A triangle must occur. Otherwise let $h_i$ count planes meeting the
set in $i$ points, $1\le i\le6$. Counting subsets of sizes zero
through three gives
\[
 \sum_i \binom{i}{j}h_i=156,\ 341,\ 330,\ 165
 \qquad(j=0,1,2,3,\ \text{respectively}).
\]
Consequently $h_4+4h_5+10h_6=20$ and
$h_2=-105+3h_4+8h_5+15h_6<0$. Fix a triangle. If its eight outside
labels have at most two per projected direction, Lemma~\ref{affine}
forces concurrence of the four singletons for all three projective
local witnesses. Again their relations lift to zero, giving four
collinear points. Some plane therefore contains six points including
the triangle.

Here is the remaining finite test in \texttt{three\_geometry.py}.
Represent that plane by the first three coordinates and normalize
the triangle to $e_1,e_2,e_1+e_2$, with another point $e_3$.
Of the $\binom{27}{2}$ choices for the remaining pair, 258 have no
four collinear. Write the outside labels as $(a,1)$, with $a\in\F_5^3$,
translating one of them to $a=0$. On a local witness $f$, the five
values $f(a)$ must be distinct, or the fourth coordinate can be chosen
to avoid them. Thus every difference direction is either a local point
or is on no local secant. Indeed projecting the six local points away
from a direction different from all six leaves every direction of
the projective line precisely when no two coincide in projection.

For each plane set, take all four-element subsets of the nonzero
vectors that pass this test against zero and each other, checking
successive differences as the subset grows. This gives 1944 cases.
Imposing the line and plane bounds leaves 240. For each the verifier
finds five six-point planes. Number them $1,\ldots,5$ and name each
ordinary label by the pair of planes missing it. The remaining label
is on none. Choose representatives $w_i$ for the pairs $\{i,5\}$
by fixing $w_1$ and requiring $w_1-w_i$ to represent $\{1,i\}$.
All other pairs are represented by $w_i-w_j$, and the last label by
$\sum w_i$. Since the labels span, the four $w_i$ are independent.
\end{proof}

\begin{lemma}\label{lift}
Suppose a list of thirteen labels in rank five has strictly positive
slack on all nonzero proper subspaces. If contraction by a line
followed by merging a triple or two disjoint pairs gives \eqref{K},
then the list has a witness.
\end{lemma}
\begin{proof}
A six-point plane pulls back into dimension four with at most seven
labels. Thus the merged triple must be special, and in the two-pair
case one of the pairs must be special, by Lemma~\ref{model}.
Take the contracted label direction to have value one. The ten edges
now impose shifted difference constraints on $x_1,\ldots,x_4$,
where $x_5=0$. In the two-pair case take the repeated edge to be
$\{1,5\}$. Translate the four variables so the four chosen star
edges forbid zero. The repeated edge, if present, forbids a second
value which we normalize to one by common scaling. Its two lifts
are distinct by strict slack in dimension one. The special lifts
forbid at most three sums, or two in the two-pair case.

For each of the $5^6$ tuples $(c_{ij})_{1\le i<j\le4}$ test the
$4^4$ nonzero tuples $x$ with $x_i-x_j\ne c_{ij}$, omitting
$x_1=1$ when the repeated edge is present. The function
\texttt{lifts} of \texttt{three\_geometry.py} finds every sum attainable
unless all shifts vanish or, in the repeated case, precisely the three
shifts $c_{1j}$ equal one and the rest vanish. In the first exception
the ten ordinary lifts are in rank four. In the second choose the
other lift of $\{1,5\}$ and replace $x_1$ by $x_1-1$ on the slice,
with the same consequence. Both violate strict slack.
\end{proof}

\section{Three surplus labels}\label{sec:three}

We first record how we recognize members of $\mathcal C_3$.
In dimensions at most ten, any list of maximum surplus at most
two with no surplus two in dimensions one or two has a witness.
Indeed use $\EX(12)$, or solve a smallest subspace attaining two
by Lemma~\ref{minimum} and Proposition~\ref{nocover} and extend
by Lemma~\ref{extension}.

\begin{lemma}\label{recognize}
Let $5\le m\le10$. Suppose a blocking list in dimension $m$ has
total surplus three and all proper surpluses at most two, with no
surplus two in dimensions one or two. Then it belongs to
$\mathcal C_3(m)$. The assertion also holds for $m=4$ if surplus
one in dimension two is excluded.
\end{lemma}
\begin{proof}
The list spans since the surplus in a smaller span would exceed three.
A proper subspace attaining two can be solved as just explained,
and the outside projections have maximum surplus one. Extend by
$\EX(12)$ and Lemma~\ref{extension}. Now suppose $S$ has surplus
one and minimum dimension $r$ with this property. For $r=1$ delete
one repeated direction and use the preceding two-surplus observation.
Put $k=m-r$. The $2k+2$ outside labels project with nonpositive
surplus on proper subspaces of the quotient. For $k=1$ a shift after
solving on $S$ suffices.

For $k=2$ we have $r\ge3$. The six outside labels span dimension at
least three, so choose a nonzero $h$ in the intersection of their span
with $S$. Solve on $S$ with $h$ added. This list has surplus two and
all proper surpluses at most one. For $k>2$ just solve on $S$.
Contract the kernel of this local witness in $S$, merging all local
labels to one. In rank $k+1$ the total surplus is one. Subspaces
containing the merged point have proper surplus at most $-1$.
For those missing it, projection along the point gives nonpositive
surplus except possibly in dimension $k$, where it is at most two.
For $k=2$ equality would require all six outside labels there,
contrary to the choice of $h$. The two-surplus observation finishes
the proof.
\end{proof}

Assume \eqref{threegoal} false and take the least $m$ in that range
with a member $M$ of $\mathcal C_3(m)$. Deleting any label gives a
solvable list by the two-surplus observation, so $M$ is simple.

\begin{lemma}\label{strict}
Every nonzero proper subspace has positive slack. A subspace of
codimension two cannot have slack one.
\end{lemma}
\begin{proof}
Let $S$ be a nonzero proper subspace of minimum dimension $r$ with
slack zero, and set $k=m-r$. Simplicity gives $r\ge2$. Suppose first
that $k\ge2$. The $2k+3$ outside labels have span meeting $S$
nontrivially by the proper surplus bound. For $k\ge3$ choose a
nonzero $h$ in this intersection and solve on $S$ with $h$ added
by $\EX(12)$. For $k=2$ two of the seven outside labels project
to proportional directions. Their span meets $S$ in a line by
simplicity. The other five have rank at least three and their span
also meets $S$ nontrivially. Add a nonzero label from each intersection
when solving on $S$. This is allowed since $r\ge3$ and the augmented
list has total surplus two with proper surpluses at most one.

Contract the local kernel and merge as in Lemma~\ref{density}.
The quotient has total surplus two. For a proper preimage $F$
containing $S$ the new surplus is $-1-\delta(F)$. If $F$ does not
contain $S$ and $F+S$ is proper, the new surplus is at most
$-\delta(F+S)\le0$. In the remaining case $F$ is a hyperplane
missing at least one outside label, or at least two when $k=2$,
by the choice of local witness. Thus the new surplus is at most two,
with equality possible only in dimension at least three.
This contradicts the two-surplus observation.

We are left with $k=1$. Normalize the five outside labels to value
one on a functional with kernel $S$. Some pair has difference
spanning no local label. Otherwise no three of the five are affinely
collinear, since their line together with the difference direction
would give four labels in rank two, a smaller tight subspace.
If their affine dimension is $l=2$, the ten pairs determine at least
five directions, since each accounts for at most two pairs. These
directions are all local in rank two. If $l\ge3$, the differences
of an affine basis give $\binom{l+1}{2}$ distinct local directions
in dimension $l$. This exceeds $2l$ for $l\ge4$, and for $l=3$
contradicts minimality since $r\ge4$. This proves the pair claim.
Contract its difference in $S$. The inactive list has total surplus
two in dimension $m-2\ge3$, with proper surplus at most one by
minimality of $S$. Solve there and shift past at most four values.

Finally, for a codimension-two $S$ of slack one, the eight outside
directions have multiplicities at most two by strict slack. Every
local witness induces an affine cover, so Lemma~\ref{affine} forces
concurrence of the four singletons. Each projected relation on these
four lifts to zero, since a nonzero lift could be added to the local
list and avoided by $\EX(12)$. Four labels of rank two contradict
strict slack.
\end{proof}

\begin{lemma}\label{threegirth}
The girth is at least five and the evaluation distance at least seven.
\end{lemma}
\begin{proof}
A triangle or, in its absence, a four-circuit compresses as in
Lemma~\ref{density}. Strict slack guarantees that the span of the
triangle contains no further label. The quotient has rank $m-1$,
surplus three and proper surplus at most one by Lemma~\ref{strict}.
If $m=5$, surplus one in rank two would require slack one in a
preimage of codimension two, also excluded. Lemma~\ref{recognize}
now contradicts the choice of $m$ for $m>5$. For $m=5$ apply
Lemmas~\ref{model} and~\ref{lift} instead.

Strict slack gives distance at least six. At weight six use the
pair and extra label of Lemma~\ref{sixweight}. The inactive labels
with the extra label have total surplus two in dimension $m-2$ and
proper surplus at most two by strict slack. Equality in dimensions
one or two would require at least three or five inactive labels in
dimension two or three, respectively, contrary to girth. The
two-surplus observation gives the contradiction.
\end{proof}

\subsection{Finite inequalities for the three-surplus step}\label{ss:threeineq}
We specify the numerical inputs before applying them. First, for a
length $N$ evaluation code of dimension $t$, distance at least $d$
and dual distance at least five we have Table~\ref{tab:ordinary}.
The last row is for later use. Put $f(a)=\sum c_i K_i(a;N)$.
For the $V_5$ bounds require $W_N=0$, $c_5=-s<0$, $c_i\ge0$
for $i>5$ and $f(a)\le0$ for $d\le a<N$. Then
\[
 V_5\ge \frac{5^t c_0-f(0)}{5^t s}.
\]
For a target $\epsilon W_N$, $\epsilon=\pm1$, retain $s>0$ and the sign test on $d\le a<N$, and require
$c_i\ge0$ for $i\ge5$ and $f(N)\le\epsilon s$. The lower bound is
$(5^t c_0-f(0))/s$. Both statements follow on summing $f$ over
the code by \eqref{mac}. The short coefficient lists and sign
checks are in \texttt{three\_counts.py}.

\begin{table}[ht]
\caption{Ordinary bounds. Only rows with target $V_5$ assume
blocking.}\label{tab:ordinary}
\centering
\begin{tabular}{rrrrr}
\toprule
$N$ & $t$ & $d$ & Target & Lower bound\\
\midrule
8 & 5 & 2 & $-W_8$ & $-1588/3$\\
10 & 6 & 2 & $-W_{10}$ & $-1756$\\
13 & 5 & 7 & $V_5$ & $792$\\
15 & 6 & 8 & $V_5$ & $8344/25$\\
17 & 7 & 8 & $W_{17}$ & $6322/81$\\
19 & 8 & 8 & $V_5$ & $1062396/3041$\\
24 & 11 & 9 & $V_5$ & $108635489882/153107945$\\
\bottomrule
\end{tabular}
\end{table}

For the second calculation split $2m+3$ coordinates into a closed
set of $\ell$ labels of rank $\ell-2$ and the remaining $b=2m+3-\ell$.
Here closed means that the span contains no further label.
Assume primal distance at least $\ell+1$ and girth at least five.
The three possible local relation planes needed here have the following
generators, displayed as pairs of rows.
\begin{align*}
 L_0&:\quad(1,0,1,1,1,1),\quad (0,1,1,2,3,4),\\
 L_1&:\quad(1,1,0,0,1,1,1),\quad (0,0,1,1,1,1,s),\quad s=2,3,4,\\
 L_2&:\quad(1,1,0,0,1,1,1),\quad (0,0,1,1,1,2,3).
\end{align*}
Use the coset histograms of Section~\ref{sec:seven}, now zeroing
the two pivot entries in the representatives. The three types have
$6,29,32$ histograms, respectively, independent of $s$ in type one.
With $H$ the histogram of the plane itself the equations are
\begin{align*}
 \sum_{a,c} K_i(a;\ell)K_j(c;b)W_{ac}-5^m\sum_h h_i N_{j,h}&=0,\\
 \sum_c W_{ic}&=5^{m-\ell}\sum_a H_a K_i(a;\ell),\\
 \sum_{j,h} h_i N_{j,h}&=5^{m+3-\ell} S_i(\ell).
\end{align*}
The first margin is integral even for $m<\ell$, by applying
\eqref{mac} to the plane and multiplying by $5^{m-\ell+2}$.
The second follows from surjectivity of the dual projection.

Fix $W_{00}=N_{0,H}=1$ and all other cells at outside weight zero
to zero. Impose both distances and $N_{1,h}=0$ by closure. For the
remaining $W_{ac}$ use the smaller of $5^m$ and $S_c(b)$ as upper bound,
since projection to the outside is injective. For $N_{j,h}$ use
the smaller of $5^{m+1}$ and $S_j(b)$, the outside image having
dimension $m+1$. Formula~\eqref{dual} with scale $10^{30}$ gives
\begin{equation}\label{smallbounds}
\begin{array}{c|cc}
 &m=6&m=7\\ \hline
 L_0 & W_{6,9}>75 & W_{6,11}>150
\end{array}
\qquad
\begin{array}{c|cc}
 &m=6&m=8\\ \hline
 L_1 & W_{7,8}>29 & W_{7,12}>74\\
 L_2 & W_{7,8}>25 & W_{7,12}>4
\end{array}
\end{equation}
The entries of \texttt{three\_local.json} are indexed by $m,\ell$
and the type number. Rows are in the displayed order, indices
increasing lexicographically.

\subsection{Small flats}

\begin{lemma}\label{threesix}
There are no six labels in dimension four. In particular $m>5$.
\end{lemma}
\begin{proof}
Seven labels of rank four and girth five are impossible. Their
three-row relation generator would have no three columns dependent
and hence give seven projective points in a plane with no three
collinear. Through each selected point all six lines would be secants,
so the lines through an unselected point would partition the seven
points into pairs. Thus any six in rank four are closed. Their
relation generator has six distinct projective columns by girth,
giving type $L_0$. For $m=6,7$ this contradicts \eqref{smallbounds}.

For $m=5$ let $S$ be the four-dimensional span. Its six labels
have 40 projective witnesses, by inclusion-exclusion or
\eqref{mac} with the 24 nonzero local relations all of weight five.
Normalize the seven outside labels on a functional with kernel $S$.
For any local witness their seven values under an extension must
exhaust the field. At most three unordered pairs have equal values.
On the other hand, the difference for each pair is in the span
of no two local labels by girth. Contracting this direction leaves
six distinct points of a projective plane with no four collinear.
There are at most four collinear triples, since each point lies on
at most two such triples. Hence at least $31-6\cdot6+15-4=6$
lines miss the six points. This gives at least six projective
witnesses killing the difference. But $21\cdot6>40\cdot3$.

For $m=8$ contract the common plane of the two triples as in
Lemma~\ref{smallflat}. The quotient has rank six and surplus three.
For a proper preimage $F$ the new surplus is $4-\delta(F)-2k$
if $k$ groups lie in $F$. A surplus of at least two requires $k=0$
and $\delta(F)\le2$. Adjoining the six labels gains at most two
dimensions, so strict slack forces the full space. Thus
$c=\codim F\le2$. Surplus three would leave just $2c+4$ labels
outside $F$, contrary to \eqref{griesmer} for distance seven.
Surplus two occurs only in quotient dimension at least four.
Lemma~\ref{recognize} contradicts minimality.

Finally for $m=5$, Table~\ref{tab:ordinary} forces at least
$792/4=198$ five-circuits. No two can share four labels, since
six labels in dimension four have been excluded. They use at least
$198\cdot5>\binom{13}{4}$ distinct four-subsets.
\end{proof}

\begin{lemma}\label{threenine}
For $m=8$ no nine labels have rank five, and no eight labels have
rank five.
\end{lemma}
\begin{proof}
Suppose $S$ has dimension five with nine labels. The ten outside
labels project to rank three with at most three on a projective
line by distance seven. They are distinct, since a doubled point
would leave eight other positions on six lines, each with room
for at most one more position. For each projective witness $f$
on $S$, homogenize the ten outside equations for extending it,
including a single copy of the homogenizing variable $z$.
These eleven labels of rank four block. Planes through $z$ contain
at most four labels, and lines not through $z$ have at most three,
by projection. A plane missing $z$ cannot have $a\ge7$ labels.
Indeed $7\le a\le10$ distinct points with at most three per line
do not block a projective plane of order five. Otherwise counting
points and pairs on lines gives $3(6a-31)-2\binom a2<0$ lines
meeting the set twice. Extend a witness in this plane past at most
four outside labels by a shift.

By Lemma~\ref{model} the homogenized list is \eqref{K} and $z$ is
special. Thus for each $f$ at least ten triples among the projected
ten lift to collinear triples after homogenization, from the ten
triangles of the complete graph. There are at most thirteen candidate
triples, since each point is in at most four by the line bound.
For each triple its unique relation lifts to a nonzero label in $S$
by girth. For the triple to be collinear after homogenization,
$f$ must kill that label. There are at most $4^4/4=64$ projective
witnesses doing so, by taking a basis from the projected local
labels in the four-dimensional quotient, or none if a loop results.

But the nine local labels have more than 90 projective witnesses.
Their relation code has dimension four and minimum distance at least five. There are at most $4\lfloor
\binom94/5\rfloor=100$ relations of weight five by Lemma~\ref{threesix}.
Applying \eqref{mac} to this code gives the lower bound
\[
 \frac{5^5}{4}\left(\frac45\right)^9
 \left(1-\frac{100}{4^5}-\frac{524}{4^7}\right)>90,
\]
since even weights contribute positively. Now $90\cdot10>13\cdot64$,
a contradiction.

If there are eight in rank five, they are therefore closed.
Their relation generator gives eight distinct projective points in a
plane with no four collinear, as in Lemma~\ref{smallflat}. Use the
same partitions into two quadruples with no collinear triple in
either. We may arrange that no nonzero evaluation supported on the
eight labels kills the contracted subspace $D$. Indeed such evaluations
have dimension at most one by \eqref{griesmer} and distance seven.
If one has weight seven it cannot kill $D$, since each group would
be either entirely active or entirely inactive. In the weight-eight
case take two allowed partitions differing by the exchange of just
one pair across the parts. Such a pair exists for every one of
the 6690 normalized sets, by the extra test in \texttt{arc.py}.
If the evaluation kills both kernels, the sum of the generator
columns weighted by the evaluation on each part must vanish for
both partitions. Subtraction would make two columns proportional.

As before the quotient has rank five and surplus three. Any proper
preimage $F$ with new surplus $u\ge2$ has
$u=6-\delta(F)-3k$ for $k$ local groups in $F$. We have
$\delta(F)\ge2$ in dimensions at least three by girth,
Lemma~\ref{threesix}, the nine-label exclusion, Lemma~\ref{strict}
and distance seven. Thus $k=0$ and $\delta(F)\le4$.
Adjoining the eight labels gains at most two dimensions, forcing
$c=\codim F\le2$ by strict slack. If $u\ge3$, the complement
has size at most $2c+6$. For $c=2$ extend a local evaluation
supported on one group by zero on $F$, possible since $F\cap S=D$.
Its weight is at most $4+2=6$. For $c=1$ there is a nonzero
evaluation supported exactly on the eight labels killing $D$.
Both cases are impossible. Only dimensions at least three in the
quotient can attain surplus two. Apply Lemma~\ref{recognize} and
minimality once more.
\end{proof}

\subsection{Partitions of seven values}

\begin{lemma}\label{threeeight}
The evaluation distance is at least eight.
\end{lemma}
\begin{proof}
For $m=8$ apply the weight-seven construction of Lemma~\ref{eight}.
The list on the quotient of the inactive hyperplane, with one
extra form, now has dimension five and surplus three. The argument
there bounds proper surplus by two, with equality impossible in
dimensions one and two by Lemmas~\ref{threesix} and~\ref{threenine}.
Use Lemma~\ref{recognize} and minimality.

For $m=6,7$ suppose $v$ has weight seven. Its inactive list spans
$H=\ker v$, since it has $2m-4$ labels and proper subspaces of
$H$ have strictly positive slack. The inactive evaluation distance
is at least two by Lemmas~\ref{threesix} and~\ref{strict}.
Table~\ref{tab:ordinary} gives at most 132 and 439 projective
inactive witnesses, respectively.

Normalize the seven active labels to value one on $v$.
For every inactive witness the seven values on extension use all
five field elements. Their equality classes are independent of the
extension and of projective scaling. There are 140 partitions into
five classes, with one triple or two pairs and otherwise singletons.
For each partition let $D\subset H$ be spanned by all within-class
differences. It has dimension two by girth.

If $D$ misses the inactive labels, contracting $D$ leaves a solvable
list of length $2m-4$ in dimension $u=m-3$. Indeed the proper
quotient surplus is at most two by slack two in preimage dimensions
three through $m-2$, using Lemmas~\ref{threesix} and~\ref{strict}.
Equality in dimension one or two would require four in rank three
or six in rank four. Apply the two-surplus observation.
The projected list has at least two projective witnesses for $u=3$,
and at least four for $u=4$. To see this take a basis of labels
and on its coordinate torus multiply the remaining $u+2$ forms.
Reduce modulo $X_i^4-1$. The result is nonzero and has individual
degrees at most three. If its lexicographic leading monomial has
exponents $a_i$, the number of nonzeros is at least
$\prod_i(4-a_i)$ by induction on the variables, using the leading
coefficient in the first variable. With $\sum a_i\le u+2$ the
products are at least eight and sixteen, respectively, by concentrating
the exponents as far as possible. Divide by four. Each lifted witness
induces precisely the prescribed partition, so the counts are disjoint.

We bound the number of lost partitions. Only a two-pair partition can
be lost, by girth. An inactive label in $D$ is expressed on four
active labels with nonzero coefficients summing to zero in opposite
pairs. Each expression admits at most two pairings. Write $r$ for
the active rank, which is at least five by Lemma~\ref{threesix}.

If $r=7$, there are at most ten inactive labels, each with a unique
expression. For $r=6$ the expressions of a given label form an
affine line of coefficient vectors. Let $w$ be the weight of the
unique active relation, $5\le w\le7$. Each of its $w$ varying
coordinates is zero exactly once. At most one of the other positions
is constantly zero in a representation of interest. Indeed two would
force $w=5$ and place the inactive label in the rank-four span of
a five-circuit. Thus there are at most three expressions of weight
four, each needing at least two varying zeros. In rank six there
are at most eight inactive labels when $m=6$, and at most three
in the active span when $m=7$ by distance seven.

For $r=5$ the active span contains at most one inactive label by
distance seven when $m=6$, and by Lemma~\ref{strict} when $m=7$.
If it contains one, the resulting eight labels give the same
projective-plane relation generator as in Lemma~\ref{smallflat}.
Each expression corresponds to a weight-five relation through the
inactive position, hence to a collinear triple among the seven other
positions. There are at most $\binom72/3=7$ such triples since no
four are collinear. Each determines just one expression.

At most 48 partitions are lost for $m=6$, and at most 20 for $m=7$.
The resulting lower bounds $2(140-48)>132$ and $4(140-20)>439$
contradict the upper bounds.
\end{proof}

\begin{proposition}\label{threeproved}
Equation~\eqref{threegoal} holds.
\end{proposition}
\begin{proof}
Only $m=6,7,8$ remain. Lemma~\ref{threeeight} and
Table~\ref{tab:ordinary} immediately exclude seven. In ranks six and
eight the same table requires at least 84 and 88 five-circuits,
respectively. No two share four labels by Lemma~\ref{threesix}.
If no two share three, in rank six they would use
$840>\binom{15}{3}$ distinct triples. In rank eight every pair
would be in at most $\lfloor17/3\rfloor=5$ circuits, so every
point would be in at most $\lfloor18\cdot5/4\rfloor=22$. This allows
at most $\lfloor19\cdot22/5\rfloor=83$ circuits.

Thus two circuits meet in three labels. Their union has rank five
and is closed by distance eight in rank six, or by
Lemma~\ref{threenine} in rank eight. Their two relations have no
common zero on that union. The exclusive pairs give two doubled
directions in their generator, and no direction occurs three times
by girth. If there is a third double this is type $L_1$. Otherwise
it is type $L_2$, since scaling one generator row moves the missing
nonzero slope to four. Both contradict \eqref{smallbounds}.
\end{proof}

\section{Larger ranks over the five-element field}\label{sec:larger}

We now run the same argument at three different surpluses. In the
order indicated, the conclusions are
\begin{equation}\label{cascade}
 \mathcal C_2(11)=\varnothing,\qquad \EX(13),\qquad \AJ(16).
\end{equation}
The same reasoning gives restrictions on a first failure of $\EX$
in rank fourteen. At each step assume the earlier conclusions.
Let $(t,b)$ be $(11,2)$, $(13,1)$, $(16,0)$ or $(14,1)$,
respectively. For $b=2$ take a member of $\mathcal C_2(t)$,
and otherwise take a first failure as in Section~\ref{sec:base}.
In each case $M$ has length $2t+b$. All shorter matrix assertions
needed at each stage were proved above.

We will use the following observation to choose extra local forms.
Suppose $S$ has codimension $k$, and its outside labels $T$ project
onto a spanning set modulo $S$. Put $U=\spn(T)$, $H_0=S\cap U$ and
$q=\dim H_0>0$. Assume that deleting any one label from $T$ leaves
the projections spanning, and that at most $2(q-1)$ labels are
coloops of $T$, that is, their deletion decreases $\dim U$.
There exist two nonzero forms in $H_0$ such that avoiding both on
$S$ forces every extension to be nonzero on at least two labels
of $T$. Indeed split the coloops into two sets of size at most
$q-1$. For each set choose a nonzero member of $H_0$ in all
the spans obtained by deleting just one label of that set. These
conditions each have codimension at most one in $H_0$.
A non-coloop deletion leaves $U$ itself. Thus no extension can
vanish on the result of any single deletion.

\begin{lemma}\label{deep}
The girth is at least five, the evaluation distance at least seven,
and every proper subspace of dimension at least three has slack at
least three.
\end{lemma}
\begin{proof}
For $b=0$ use Lemmas~\ref{proper} and~\ref{flat}. For $b=1$ use
Lemmas~\ref{proper} and~\ref{sixweight}, which give the first
two assertions and slack two in proper dimensions at least two.
For $b=2$ the same conclusions, in fact with distance eight, follow
from Lemmas~\ref{density}, \ref{smallflat} and~\ref{eight}.
To justify their use in rank eleven, Lemma~\ref{minimum} works
unchanged through this rank by $\EX(12)$ and $\AJ(15)$.
The proofs of those three lemmas use only these lower-rank results
and the absence of smaller members of $\mathcal C_2$ of rank at
least three, up to their separate numerical exclusions.
In particular six labels of rank four and eight of rank five are
already excluded when $b=2$.

Suppose $S$ of dimension $r\ge3$ has slack two. Girth gives $r\ge4$,
and for $b=2$ we have $r\ge6$. Put $k=t-r$. The annihilator of $S$
has dimension $k$ and support of size $2k+b+2$. By \eqref{griesmer}
with distance at least $6+b$ we get $k\ge4$.
For $b=1$ choose a nonzero $h$ in the intersection of $S$ with the
span of the outside labels, possible by the proper surplus bound.
Solve on $S$ with $h$ added by $\EX(t-1)$.

For $b=2$ use the preceding observation with $|T|=2k+4$.
The projections still span after any single deletion by distance
eight. We have $q\ge3$ by proper slack two if $U$ is proper,
and $q=r$ otherwise. If there are $a>0$ coloops, deleting all of
them leaves a proper subspace of dimension $k+q-a$ containing
$2k+4-a$ labels. Nonpositive proper surplus gives
$2k+4-a\le 2(k+q-a)$, hence $a\le 2q-4$. Solve on $S$ with the two chosen labels added
by $\EX(12)$, using slack two and simplicity for proper subspaces.

Contract the kernel of the solution in $S$ and merge the local labels.
The quotient has dimension $k+1$ and surplus $b+1$. For a proper
preimage $F$ containing $S$ the new surplus is $1-\delta(F)$.
Otherwise $F\cap S$ is the kernel, so the new surplus is
$2r-2-\delta(F)$. If $F+S$ is proper this is at most
$2-\delta(F+S)\le0$. In the remaining case $F$ is a hyperplane
missing at least $b$ outside labels. The surplus is at most two,
in quotient dimension $k\ge4$.
For $b=1$ the dimension $k+1$ is at most ten at $t=13$, or eleven
at $t=14$. Apply Lemma~\ref{minimum} with the available exclusions.
For $b=2$ the dimension is five or six. Apply
Lemma~\ref{recognize} and Proposition~\ref{threeproved}.
\end{proof}

\begin{lemma}\label{intersections}
Two five-circuits have at most one label in common, as do a
five-circuit and a six-circuit. Two six-circuits meet in at most
three labels. There are no seven labels in dimension five and no
nine in dimension six.
\end{lemma}
\begin{proof}
Every five-circuit is closed by Lemma~\ref{deep}. Compress it by any
pair and complementary triple as in the proof of
Proposition~\ref{uptotwelve}. The quotient has rank $t-2$, total surplus
$b+1$ and proper surplus at most one by Lemma~\ref{deep}. It still
blocks. The same conclusion applies to compression of any closed
six-circuit by three pairs.

Each such quotient must have girth at least five. For $b=0$ this
would be a first failure of $\EX$ in rank fourteen, and
Lemma~\ref{proper} applies by $\AJ(14)$. For $b=1$ it would
have to contain a member of $\mathcal C_2$ by Lemma~\ref{minimum}.
In dimension eleven none exists, and in dimension twelve it would
itself be the least such member in dimensions at least three.
Here the minimum argument is valid by $\EX(12)$, and the girth
part of Lemma~\ref{density} applies. For $b=2$ the quotient belongs
to $\mathcal C_3(9)$ by Lemma~\ref{recognize}. The proofs of
Lemmas~\ref{strict} and~\ref{threegirth} apply verbatim, since
Proposition~\ref{threeproved} excludes ranks five through eight.

Two five-circuits sharing a pair therefore give a contradiction.
Merge that pair in one circuit. The other relation retains at most
four terms and is nonzero because some outside label retains its
coefficient. The same argument merging a triple excludes a
six-circuit meeting a five-circuit in at least three labels.

If seven labels have rank five, their two-row relation generator
has no zero column since six labels cannot have rank four. No
projective direction occurs more than twice by girth. At least
one direction repeats, since there are only six directions.
Its annihilator gives a five-circuit. A second double gives another
five-circuit sharing three labels. If there is just one double,
a singleton gives a six-circuit meeting the five-circuit in four
labels. These supports are minimal since zero sets of independent
relations in this two-dimensional space are disjoint. This proves
the seven-label exclusion.

All six-circuits are now closed. In one of them merge any shared
pair with a five-circuit, or two disjoint shared pairs with another
six-circuit. A surviving relation of at most four terms contradicts
the quotient girth, as before. For distinct six-circuits an outside
label exists by minimal dependence and equal sizes.

Lastly, for nine labels in dimension six their three-row relation
generator has any two columns independent, since deleting two
positions leaves seven labels of rank at least six. The nine
projective points have at most four per line. Lines of size four
or three give five- or six-circuits, respectively, since no
different line contains their selected points. A four-point and
a three-point line cannot coexist, as their complementary supports
meet in at least two positions. Two four-point lines cannot share
a selected point either. Through each point the other eight lie
on six lines, forcing a line with at least three points. If there
is a four-point line, the nine points must therefore partition into
fours. Otherwise at least two three-point lines pass through each
point, yielding two six-circuits meeting in four positions.
\end{proof}

\begin{lemma}\label{distnine}
The evaluation distance is at least nine.
\end{lemma}
\begin{proof}
For $b=0,2$ distance eight is already known. For $b=1$ apply
the weight-seven construction of Lemma~\ref{flat}. The list in
dimension $t-3$ has total surplus one and proper surplus at most one
by Lemma~\ref{deep}. This contradicts $\EX(12)$.

Suppose $v$ has weight eight. Normalize its active labels to have
value one. Let $T$ be their sum, so $v(T)=3$. Their rank $r$ is
at least six by Lemma~\ref{intersections}. Choose a basis from them,
omitting from further consideration a basis member with nonzero
coefficient in $T$. Among the remaining $\binom{r-1}{4}$ quadruples
some quadruple spans no inactive label. For $r=6$ there are no
inactive labels in the active span by the nine-label exclusion.
For $r=7,8$ there are at most $2r-11$ by Lemma~\ref{deep}, and
each can spoil at most one quadruple by girth. The chosen quadruple
also misses $T/3$ in its span.

Fix one label $a$ of this quadruple and contract the three-dimensional
space $D$ of its differences inside $H=\ker v$. Retain the inactive
labels and adjoin $h=T-3a$, nonzero modulo $D$. A witness would
make the four values equal. Counting them once gives five values
with nonzero sum, so a shift would succeed. The quotient therefore
blocks in dimension $t-4$ with total surplus $b+1$.

For $D\subseteq F\subsetneq H$, adjoining $a$ adds at least four
labels in one dimension, giving $\delta(F)\ge5$ by
Lemma~\ref{deep}. Proper surplus after adding $h$ is at most
$6+1-5=2$. Equality in dimension one or two would require at least
three or five inactive labels, respectively, giving seven labels
in dimension five or nine in dimension six after adjoining $a$.
For $b=2$ apply Lemma~\ref{recognize} and
Proposition~\ref{threeproved} in rank seven. For $b=1$ apply
Lemma~\ref{minimum} in rank nine or ten. For $b=0$ the ambient
dimension is twelve. Any subspace attaining surplus two is proper,
so one of least dimension has dimension at most eleven. It must
block by Lemma~\ref{extension}. The extended Lemma~\ref{minimum}
now gives a member of $\mathcal C_2$ in ranks three through eleven,
contrary to \eqref{cascade} in rank eleven and
Proposition~\ref{nocover} in lower ranks. If none attains
two, $\EX(12)$ suffices.
\end{proof}

\begin{proof}[Proof of \eqref{cascade}]
By Lemma~\ref{intersections} there are at most
$\lfloor\binom{2t+b}{2}/10\rfloor$ five-circuits. In rank eleven
Table~\ref{tab:ordinary} and Lemma~\ref{distnine} give
$V_5>709$, hence at least 178 circuits, whereas at most 27 are
possible. This proves the first assertion.

For rank thirteen apply the polynomial test of
Section~\ref{ss:threeineq} with $N=27$, $d=9$, using the coefficients
in \texttt{dimension16/replay.py}. The test gives
\[
 V_5\ge
 \frac{5^{13}\cdot38926787768453200-26963429933213769531250000}
 {5^{13}\cdot40542219353020}>415 .
\]
This requires at least 104 five-circuits, exceeding the upper
bound 35. Thus $\EX(13)$ holds.

Finally take the symmetric arrays in order sixteen with distances
nine and five and $W_{16,16}=0$. Use the sixteen positive-index
primal row sums, followed by \eqref{mac} with $5^{16}V$ on the
positive side for $1\le i\le j\le16$ in lexicographic order.
Fix the axes, and bound each other allowed cell by the smaller
row sum. Formula~\eqref{dual} with the two lists of multipliers in
\texttt{split-nine.json}, ignoring the leading zero of the first,
gives
\[
 10^{30}(V_{1,4}+V_{2,3})\ge
 119326425090749302459555596771328 .
\]
Since the sum counts twice the number of five-circuits after
symmetrization, there must be at least 60. Their 600 pairs would be
distinct among $\binom{32}{2}=496$ pairs. This proves $\AJ(16)$.
\end{proof}

\section{From order sixteen to order seventeen}\label{sec:seventeen}

The last step uses the same three families once more. We first
prove $\EX(14)$, then exclude $\mathcal C_2(12)$. The latter step
uses a restriction on members of $\mathcal C_3(10)$, without having
to exclude that class. This will allow us to bound the distance
in order seventeen.

\begin{proposition}\label{e14}
The assertion $\EX(14)$ holds.
\end{proposition}
\begin{proof}
For a first failure in rank fourteen we have already established
Lemmas~\ref{deep}--\ref{distnine}. Split the 29 labels into blocks
of lengths 14 and 15 as in Section~\ref{sec:base}. Put
$P_i=S_i(14)$ and $Q_j=S_j(15)$. The first block is a basis,
and the second has just one projective relation of weight
$5\le\rho\le15$. Thus the primal margins are $P_i$ and
$(Q_j+4K_j(\rho;15))/5$, and the dual margins are $5P_i$ and
$Q_j$. Apart from the origins the only nonzero cell on the axes
is $V_{0,\rho}=4$. Fix $W_{14,15}=0$, the two distances nine
and five, and use upper bounds $\min(P_i,Q_j)$ and
$\min(5P_i,Q_j)$ on the remaining primal and dual cells.

The three vectors in \texttt{extra14.json} price the primal row
and column sums, followed by all cells of \eqref{mac} with
$5^{14}V$ on the positive side, in lexicographic order. Both
zeroth margin multipliers vanish. The same multipliers work for
all eleven possibilities. The minimum in \eqref{dual} over
these choices occurs at $\rho=5$ and gives
\[
 10^{32}\sum_{i+j=5}V_{ij}
 \ge 30521279935147250757592541871882240.
\]
Each five-circuit contributes four words, giving at least 77 such circuits.
Lemma~\ref{intersections} permits at most
$\lfloor\binom{29}{2}/10\rfloor=40$.
\end{proof}

\subsection{Two short relations after a contraction}

\begin{lemma}\label{justone}
A member of $\mathcal C_3(10)$ contains at most one circuit of
size at most four and has no six labels in dimension four.
\end{lemma}
\begin{proof}
Every deletion has a witness by the two-surplus observation, so
the list is simple. Lemma~\ref{strict} applies. Its proof uses
only $\EX(12)$ and the two-surplus observation in dimensions at
most ten. In particular the distance is at least six.

Compress any triangle, or a four-circuit whose span contains no
triangle, by the construction of Lemma~\ref{density}. In the latter
case the intersection of the two pair spans is a direction containing
no label, as a label there would yield a triangle. The quotient has
rank nine, total surplus three and proper surplus at most one.
By Lemma~\ref{recognize} it is in $\mathcal C_3(9)$, hence
has girth at least five by the argument of Lemma~\ref{threegirth}
and Proposition~\ref{threeproved}. Any other circuit of size at
most four uses some label outside the compressed circuit. Its
relation would remain nonzero with at most four terms. Compressing
a triangle first if there is one proves the first assertion.

Suppose a four-dimensional space $S$ contains at least six labels.
If it contains a short circuit as above, compress inside $S$, using
a triangle in $S$ first if available. The image contains at least
four labels in dimension three, impossible. Thus the local girth
is at least five, and there are exactly six labels as in the proof of
Lemma~\ref{threesix}. Split these into two triples and contract
their common plane $D$. We may choose the partition so that
no weight-six evaluation supported on these six kills $D$.
Indeed there is at most one such projective evaluation by
\eqref{griesmer}. If it kills $D$, the sum of the local relation
generator columns weighted by its values on either triple is zero.
This cannot persist after exchanging one label across the parts,
since the columns are pairwise nonproportional. All such partitions
are allowed since any four local labels are independent.

As in Lemma~\ref{threesix}, a proper preimage $F$ giving surplus
at least two must contain no triple, have $\delta(F)\le2$ and
satisfy $F+S=E$. Thus $\codim F\le2$. Surplus three requires
$\delta(F)=1$. This is impossible in codimension two by
Lemma~\ref{strict}, and in codimension one would give the
weight-six evaluation excluded by our choice of $D$. Hence the
quotient has total surplus three, with proper surplus at most two
and equality only in dimensions at least six. Lemma~\ref{recognize}
would give a member of $\mathcal C_3(8)$, a contradiction.
\end{proof}

\begin{proposition}\label{two12}
There is no member of $\mathcal C_2(12)$.
\end{proposition}
\begin{proof}
Suppose otherwise. By \eqref{cascade} this is the least rank
at least three with such a list. Just as in Lemma~\ref{deep},
the geometric conclusions of
Lemmas~\ref{density}, \ref{smallflat} and~\ref{eight} apply,
now with $\EX(12)$ and $\AJ(16)$. We also have slack three in
proper dimensions at least three by the proof of Lemma~\ref{deep}.
Indeed in the argument for $b=2$ we have $r\ge6$ and $4\le k\le6$,
so the quotient calling for Proposition~\ref{threeproved} has
dimension five through seven.

Every five-circuit is closed. Compressing a five-circuit by a
pair and a triple, or a closed six-circuit by three pairs, gives
a member of $\mathcal C_3(10)$ by Lemma~\ref{recognize}, since
proper surplus is at most one by slack three. There cannot be nine
labels of rank six. Their three-dimensional relation code would have
a word of weight at most six by \eqref{griesmer}. If the local set
contains a five-circuit, compress that circuit. Otherwise take a
six-circuit. Its span contains no seventh label, since seven labels
of rank five have a relation of weight at most five, and the
rank-six space is closed at nine labels by slack three.
Either compression leaves six labels of rank four, violating
Lemma~\ref{justone}.

It follows that the distance is at least nine. To see the detail
at weight eight, use the quadruple in Lemma~\ref{distnine}. The
active rank is at least six since eight in dimension five have
already been excluded. The nine-label exclusion handles rank six,
and the same basis count works in larger ranks. Contracting the
three differences and adjoining the indicated extra label gives
a blocking list of surplus three in dimension eight, with proper
surplus at most two. Equality in dimension two would give nine
labels of rank at most six. Equality in dimension one is harmless
here and also in the next argument. Solve on that line and extend
by Lemma~\ref{extension}, since outside projections have maximum
surplus at most one and $\EX(14)$ is available. Now
Lemma~\ref{recognize} contradicts Proposition~\ref{threeproved}.

Each pair belongs to at most two five-circuits. Suppose three
distinct such circuits share a pair. Compress the first using the
given pair. The second and third relations both map to nonzero
relations of weight at most four. By Lemma~\ref{justone} their
images are proportional. Indeed a relation of weight at most four
contains a circuit, and subtracting a multiple of that circuit
to cancel one coordinate would otherwise exhibit another one.
The map of relation spaces has kernel the single relation on
the first five labels, since it leaves every outside coefficient
unchanged. Hence the three original relations span a plane.
If the union of their supports has size $a$, their three zero
sets within the union are pairwise disjoint, because any two
span the plane. All miss the shared pair. Thus $3(a-5)\le a-2$,
so $a\le6$. The union has rank at most $a-2$, contradicting
the exclusion of six in dimension four.

Finally the ordinary test of Section~\ref{ss:threeineq} for length
26, dimension twelve and distance nine, with the list in
\texttt{dimension17/replay.py}, gives
\[
 V_5\ge \frac{1064949506608}{2982613235}>356.
\]
The resulting 90 or more five-circuits require at least 900 pair
incidences. There are at most $2\binom{26}{2}=650$.
\end{proof}

\subsection{The weight-nine direction}

\begin{lemma}\label{nextcase}
For a first failure of $\EX$ in rank fifteen, or a first matrix
failure in order seventeen, the conclusions of
Lemmas~\ref{deep}--\ref{distnine} hold.
\end{lemma}
\begin{proof}
In rank fifteen, Lemma~\ref{deep} for $b=1$ needs the two-surplus
exclusion through $t-3=12$ and lower-rank extra-label avoidance,
now available. The compressed lists in Lemma~\ref{intersections}
would belong to $\mathcal C_2(13)$ by the extended
Lemma~\ref{minimum}, using $\EX(14)$ and $\AJ(16)$.
They would have girth at least five by the proof of
Lemma~\ref{density} and Proposition~\ref{two12}.
In Lemma~\ref{distnine} the weight-seven step uses $\EX(12)$
and the weight-eight step the two-surplus exclusion through rank
eleven. This proves all three conclusions.

In order seventeen use Lemma~\ref{flat} with $\EX(13)$.
The compressed lists of surplus one have rank fifteen and would
be first failures by Proposition~\ref{e14}. Thus they have the
girth required in Lemma~\ref{intersections}. For weight eight
the quotient of dimension thirteen and total surplus one needs
only the two-surplus exclusion through rank twelve on its proper
subspaces, and $\EX(13)$ otherwise.
\end{proof}

\begin{lemma}\label{slackfour}
In a first matrix failure of order seventeen all proper subspaces
of dimension at least five have slack at least four.
\end{lemma}
\begin{proof}
Dimensions five and six follow from Lemma~\ref{nextcase}.
Suppose $S$ of dimension $r\ge7$ has slack three. Set
$k=17-r$. Its annihilator is supported on $2k+3$ labels with
distance at least nine, so $k\ge6$ by \eqref{griesmer}.
Choose a nonzero $h$ in the intersection of $S$ with the span
of the outside labels, possible by the proper surplus bound.
Solve on $S$ with $h$ added, by $\EX(14)$ and the proper slack
bounds. Contract the kernel of this solution and merge the local
labels. The new list has total surplus two in dimension $k+1\le11$.

A proper preimage $F$ containing $S$ gives surplus $2-\delta(F)$.
If $F$ does not contain $S$ and $F+S$ is proper, the surplus is
at most $3-\delta(F+S)\le0$. In the remaining case the hyperplane
$F$ misses at least one outside label by the choice of $h$, so the
surplus is at most two in quotient dimension $k\ge6$.
Lemma~\ref{minimum} and \eqref{cascade} give a contradiction.
\end{proof}

\begin{lemma}\label{tenseven}
In this matrix failure no ten labels have rank seven.
\end{lemma}
\begin{proof}
Let $S$ be their span. By Lemma~\ref{slackfour} these are all
its labels. A five- or six-circuit in $S$ can be compressed as
in Lemma~\ref{intersections}, leaving seven labels of rank five
in a first failure of $\EX$ in rank fifteen. This contradicts
Lemma~\ref{nextcase}.

The three-row generator of the local relation space thus has at
most three columns on any projective line. There is no zero column,
since a zero and nine remaining positions would force some plane
of the column space to contain at least four positions, by counting
through a nonzero point. A repeated point would leave at least
eight positions on six lines with room for only one more on each.
Thus we have ten distinct points of a projective plane of order five.

These points admit a partition into two collinear triples and a
quadruple with no collinear triple. For the finite check take a
projective frame, which exists as in Lemma~\ref{smallflat}.
Among the $\binom{27}{6}$ completions, 5978 satisfy the line bound.
List the three-point intersections with the 31 lines and select
two disjoint intersections whose union meets every such intersection.
The function \texttt{ten\_points} in \texttt{dimension17/replay.py}
finds at least six unordered choices in every case.
Each group supports a full-support dependence of its columns.
Contract the common kernel $D$ of the three corresponding local
evaluations, of dimension four in $S$, and merge the groups.
This gives a list of dimension thirteen and total surplus one.

Suppose a proper preimage $F$ has quotient surplus $u\ge2$.
Let $a$ be the number of groups in $F$, $l$ their total size,
and $z=\dim(F\cap S)-4\ge a$. Then
\[
 u=8-\delta(F)-l+a,\qquad
 \delta(F+S)\le4-u+a-2z.
\]
Indeed adjoining $S$ adds $10-l$ or more labels in $3-z$
dimensions. By Lemma~\ref{slackfour}, $F+S$ is the whole space.
Thus $c=\codim F=3-z$. Its annihilator has dimension $c$ and
support of size $2c+\delta(F)\le2c+6-2a$. Distance nine and
\eqref{griesmer} exclude $c=1,2$. For $c=3$ we have $F\cap S=D$.
At most two nonlocal labels lie outside $F$. Extend the local
evaluation on a triple by zero on $F$, obtaining weight at most
five, a contradiction. Hence $\EX(13)$ solves the quotient.
\end{proof}

\begin{proposition}\label{a17}
The assertion $\AJ(17)$ holds.
\end{proposition}
\begin{proof}
Assume a failure. By Lemma~\ref{nextcase} its distance is at least
nine. For a weight-nine direction $v$ normalize the nine active
labels to value one and call their sum $T$, so $v(T)=4$.
Their rank $r$ is at least seven by the nine-label exclusion.
Choose an active basis and omit one member having nonzero
coefficient in $T$. Among the remaining five-subsets there is
one whose span contains no inactive label. Indeed there are at
most $2r-13$ inactive labels in the active span by
Lemma~\ref{slackfour}. Each uses at least four basis labels and
therefore spoils at most $r-5$ of the subsets. For $7\le r\le9$,
\[
 \binom{r-1}{5}>(2r-13)(r-5).
\]
The selected five also miss $T/4$ in their span.

With $a$ one of the five, contract the space of their differences
in $\ker v$. Retain the inactive labels and adjoin $T-4a$.
This gives 26 nonzero labels in dimension twelve. A witness
would merge the five values to one, leaving five values of
nonzero sum. A shift would then give a witness upstairs.
For any proper preimage in $\ker v$ containing the differences,
adjoining $a$ adds at least five labels in one dimension.
Lemma~\ref{slackfour} therefore gives slack at least seven
before adjoining $a$. The proper quotient surplus is at most
$8+1-7=2$. Equality in dimension one can be excluded as in
Proposition~\ref{two12}. Equality in dimension two gives at least
five inactive labels in a preimage of dimension six, hence ten
labels in dimension seven on adjoining $a$. This contradicts
Lemma~\ref{tenseven}. The extended minimum lemma and
Proposition~\ref{two12} now exclude the quotient, proving
distance at least ten.

Apply the symmetric split bound of Section~\ref{sec:larger} with
order seventeen and distances ten and five, using
\texttt{split-ten.json} from the same directory as the new verifier.
The result is
\[
 10^{30}(V_{1,4}+V_{2,3})\ge
 170031433148585931125038208760320.
\]
This forces at least 86 five-circuits. Their pairs are disjoint by
Lemma~\ref{nextcase}, so there are at most
$\lfloor\binom{34}{2}/10\rfloor=56$. This proves the proposition.
\end{proof}

\section{One more label in rank fifteen}\label{sec:e15}

\begin{proposition}\label{e15}
The assertion $\EX(15)$ holds.
\end{proposition}
\begin{proof}
Assume a first failure in rank fifteen. By Lemma~\ref{nextcase}
we have a blocking list of length 31, with girth at least five and
evaluation distance at least nine. No two five-circuits, and no
five- and six-circuit, can share a pair. In particular each label
can be in at most $\lfloor30/4\rfloor=7$ five-circuits. Hence there
are at most $\lfloor31\cdot7/5\rfloor=43$ five-circuits.

First split the list into a basis and a basis with one extra label.
If the unique projective relation on the larger block has weight
$\rho=5$ we already have a five-circuit. For $\rho=6,\ldots,16$
use exactly the two-block system of Proposition~\ref{e14} with
lengths 15 and 16 and code size $5^{15}$. The common multipliers
in \texttt{two.json} give
\[
 10^{32}\sum_{i+j=5} V_{ij}
 \ge 1342498256701784781611981319441408,
\]
the minimum occurring at $\rho=6$. This also forces a five-circuit.

We next arrange that a prescribed five-circuit $Z$ is the sole
circuit on the larger side. On the other 26 positions take the
linear matroid and the matroid of their images modulo $\spn Z$.
A partition into independent sets in these two matroids exists
by matroid union. Indeed a violation would give a sublist $X$
outside $Z$ with
\[
 |X|>\rk X+\rk(X\cup Z)-4.
\]
If $\spn(X\cup Z)$ is proper, then
$2\rk(X\cup Z)-|X|-5\le \rk(X\cup Z)-\rk X-2\le2$,
contrary to slack three in dimensions at least three.
Otherwise put $c=15-\rk X$. The violation says $|X|>26-c$,
so $c\ge1$. Since adjoining $Z$ adds at most four dimensions,
$c\le4$. The annihilator of $X$ is supported on at most $4+c\le8$
positions, contrary to distance nine. The two independent sets consequently have
sizes 15 and 11, since their ranks are bounded by these numbers.

Use blocks of lengths $15,11,5$ in that order, the last block
being $Z$. Write $P_i=S_i(15)$, $Q_j=S_j(11)$, $R_k=S_k(5)$.
The evaluation code projects bijectively onto the first block,
and also onto the product of the entire middle block with the
hyperplane on $Z$ orthogonal to its relation. Its margins are
\[
 \sum_{j,k} W_{ijk}=P_i,\qquad
 \sum_i W_{ijk}=Q_j\frac{R_k+4K_k(5;5)}{5}.
\]
The dual margins in the same order are $5P_i$ and $Q_jR_k$.
Fix the origin counts to one and the primal full-weight count
to zero. With the distances already proved, retain positive-weight
cells only under the following conditions.
\begin{itemize}
\item In the primal array $i>0$, $j+k>0$, $k\ne1$.
\item In the dual array $V_{0,0,5}=4$. All other nonzero cells
require $i>0$, $j+k>0$, $i+j\ge2$. The last inequality follows
from closure of $Z$. When $i+j+k\le6$ these cells also require
$k\le1$ by the intersection bounds. A word of weight six is a
circuit word. Otherwise it contains a five-circuit. The five
ratios of the two words there include a repetition in $\F_5^\times$,
so cancellation leaves a nonzero word of weight at most four.
\end{itemize}
Use upper bounds $\min(P_i,Q_jR_k)$ and $\min(5P_i,Q_jR_k)$
for the remaining primal and dual cells. The three vectors in
\texttt{three.json} price the displayed margins and \eqref{mac}
with $5^{15}V$ positive, in lexicographic order within each family.
Formula~\eqref{dual} gives
\[
 10^{32}\sum_{i+j+k=5} V_{ijk}
 \ge 17852229896632186901413514315570688 .
\]
The left sum must therefore account for at least 45 five-circuits,
more than the 43 possible.
\end{proof}

\begin{corollary}\label{order18}
In a least matrix failure of order eighteen the conclusions of
Lemmas~\ref{intersections} and~\ref{distnine} hold. Every proper
subspace of dimension at least five has slack at least four.
\end{corollary}
\begin{proof}
Use Lemma~\ref{flat} with $\EX(14)$. In
Lemma~\ref{intersections} compression now gives a list of rank
sixteen which would be a first failure of $\EX$ by
Proposition~\ref{e15}, so Lemma~\ref{proper} applies.
In Lemma~\ref{distnine} the quotient in the weight-eight step has
dimension fourteen. A subspace of dimension thirteen attaining
surplus two would have a preimage of dimension sixteen and slack
five. Its two-dimensional annihilator would then have support of
size nine, contradicting \eqref{griesmer} for distance eight.
Thus the two-surplus exclusions through rank twelve and $\EX(14)$
suffice. Finally the argument of Lemma~\ref{slackfour} only needs
$\EX(14)$ on the local list, since $18-k\le12$ for $k\ge6$, and
the two-surplus exclusions through rank $18-7+1=12$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{main}--\ref{coversmain}]
Combine Proposition~\ref{a17} with the results of
Alon--Tarsi \cite{AT} on proper extension fields and Yu \cite{Yu}
for primes at least seven. Proposition~\ref{e15} proves the
extra-label assertion. For the two-surplus assertion use
Proposition~\ref{nocover}, \eqref{cascade} and
Proposition~\ref{two12}. For three surplus labels use
Lemma~\ref{model} and Proposition~\ref{threeproved}.
\end{proof}

\section{A reduction for larger primes}\label{sec:prime}

The preceding shift argument also applies without the numerical
certificates. The larger field permits more identifications, at the
expense of enlarging the class of lists under consideration.

\begin{theorem}\label{large}
Fix a prime $p\ge7$. Call a list of nonzero vectors over $\F_p$
admissible if each sublist $X$ has size at most $2\rk X+p-4$.
If an admissible blocking list exists, let $m$ be the least possible
rank. There is such a list of rank $m$ with $2m+b$ labels,
$0\le b\le p-4$, girth at least five and evaluation distance at
least $p+4$. In particular $m\ge8$.
\end{theorem}

\begin{proof}
Remove repeated directions in a least-rank failure. Rank one is
impossible, and the at most $p$ labels in rank two miss a direction
of the projective line. Every proper subspace has nonpositive surplus.
Otherwise let $S$ have positive surplus, so $\dim S\ge2$. Its labels
are solvable by minimality, and adding $S$ to preimages shows the
outside projections are admissible. Lemma~\ref{extension} applies
with $e=p-4$ in smaller rank. If the total surplus is negative,
complete two independent lists to bases. At each addition at least
$p^{m-1}$ directions are outside the span of the color being
completed and fewer than $2m$ directions have been used. Maintain
simplicity by choosing an unused one. The two bases still satisfy
the proper bound.

Suppose $S$ of rank $r\ge2$ has slack $d=0$ or $1$ and is proper.
Put $k=m-r$. For $d=1$ the $2k+b+1$ outside labels span a space
meeting $S$ nontrivially. Choose $h\ne0$ in the intersection.
Solve locally with $h$ adjoined in this case and without it for
$d=0$. This is admissible by the proper bound. Contract the kernel
in $S$ and merge as in Lemma~\ref{density}. Total surplus is
$b+d-1$. For a proper preimage containing $S$ the new surplus is
at most $d-1$. If $F$ does not contain $S$ and $F+S$ is proper,
it is at most $d$. In the remaining case $F$ is a hyperplane with
at most $2k+b$ outside labels, using the choice of $h$ when $d=1$.
Thus the quotient is admissible, contradicting minimality.
We have proved slack two in proper ranks at least two. The triangle
and four-circuit exclusions of Lemma~\ref{proper} give girth five
or greater.

For a nonzero functional $v$, solve the inactive list on $H=\ker v$.
If fewer than $p$ labels are active, a shift works. At weight $p$
contract one difference of normalized active labels. By girth and
slack two the inactive quotient is loopless with nonpositive
surplus. It is solvable and there are at most $p-1$ forbidden shifts.

Suppose in turn that the minimum weight is $p+j$, $1\le j\le3$.
Normalize the active labels to take value one, and denote their sum
by $T$. We claim that some $j+1$ independent active labels span a
space containing neither $T/j$ nor any inactive label. If the active
span is proper, its rank is at least $(p+j+2)/2$ by slack two. If
it is full, \eqref{griesmer} gives
\[
 2m+p-4\ge (p+j)+2+(m-2),\qquad m\ge j+4.
\]
For $j=1,2$ use the faces of an independent set of $j+2$ active
labels. Their spans have zero common intersection and $v(T)=j\ne0$.
Girth excludes inactive labels in each face.

For $j=3$ take a basis of the active span from the active labels,
of size $r$. Omit a basis member with nonzero coefficient in $T$.
The remaining $\binom{r-1}4$ quadruples all miss $T/3$ in their
spans. Each inactive label spoils at most one quadruple since
its representation in this basis, when it exists, uses at least
four labels. In a proper span $r\ge6$ and there are at most $r-2$
inactive labels there. In a full span $r\ge7$ and there are at most
$2r-7$. Both bounds are strictly less than the corresponding
binomial coefficient, proving the claim.

Call the selected labels $a_0,\ldots,a_j$. In $H$ contract
$D=\spn\{a_i-a_0:1\le i\le j\}$, retaining the inactive labels
and adjoining $T-ja_0$. All images are nonzero by the claim.
For $D\subseteq F\subsetneq H$, adjoining $a_0$ adds at least
$j+1$ labels in one new dimension. Hence $\delta(F)\ge j+1$,
and projected surplus including the extra label is at most
$2j+1-(j+1)=j\le p-4$. The whole quotient has surplus
$b+j+3-p\le p-4$. Solve by minimality. Counting the equal group
once gives $p$ values with nonzero sum, so a shift works.
This proves the distance assertion, and \eqref{griesmer} gives
$m\ge8$.
\end{proof}

\section{Limitations and verification}\label{sec:limits}

The preceding arguments leave nine prime fields outside the known
unbounded range, of orders $5,7,11,13,17,19,23,29,31$. The first
matrix order left here is eighteen over $\F_5$.
Corollary~\ref{order18} gives distance nine and restrictions on
short circuits. Contracting four differences at weight nine
would leave 28 labels in dimension thirteen. Theorem~\ref{coversmain}
excludes the corresponding two-surplus family only through rank
twelve. The intersection restrictions alone do not give the
count needed in order eighteen. Theorem~\ref{large} concerns the least rank of failure
in a larger class. This rank may be smaller than the order of a
counterexample to the matrix conjecture. No unbounded result over
these nine fields follows.

\subsection{What is lost by averaging}
In the earlier order-fifteen relaxation \cite{fifteen}, an exact
rational table with zero full-support count survives even the
subset and line occupancy inequalities. There is a simple diagnostic.
Let $c,d$ be the column-weight histograms of $A,A^{-1}$.
Their mean has entries $W_{1i}/4$. The second moment is obtained
from the profiles by adding the two ordered endpoint contributions
for each unordered pair, then adding the mean on the diagonal.
The resulting covariance matrix must equal
\[
 \frac14(c-d)(c-d)^{\mathsf T}.
\]
It is positive semidefinite of rank at most one. The stored rational
point has a negative principal minor on bins $7,9$ and its dual has
one on bins $4,5$, as checked by \texttt{moments.py}. This rules out
one table. The proof of Proposition~\ref{nocover} requires
all outside words to admit complete fibers for a common local
relation code, an obligation absent from the averaged equations.

\subsection{Reproduction}
All finite certificates used in the proof are included in the
ancillary directory. From that directory run
\texttt{python3 check\_higher.py} with Python 3.11 or later,
without optimization flags. The checks use only the standard library.
A numerical linear program was used to find multipliers. The proofs
use their integer evaluations, independently of the reported optima.

The program first invokes \texttt{paper\_check.py} for the bounds
through dimension fifteen, including the verification of the
seven-coordinate inequality by two methods. It checks the covariance
minors, the rank-four classification and lifts, the plane partitions,
Table~\ref{tab:ordinary}, \eqref{smallbounds}, and the numerical
bounds in Sections~\ref{sec:larger}--\ref{sec:e15}.
The two- and three-block certificates for rank fifteen are in the
\texttt{extra15} directory. The independent checks
use local syndrome counts, different representatives of the cosets
and the ordered matrices of split counts in dimensions sixteen and
seventeen.

The Lean 4.19.0 files check the numerical bounds \eqref{nine} and
\eqref{ten}, the split bound in Proposition~\ref{nocover},
Table~\ref{tab:ordinary}, \eqref{smallbounds}, and the tests in
ranks thirteen through fifteen with one extra label, rank twelve with
two surplus labels, and orders sixteen and seventeen by kernel
reduction. The integer multipliers and lists of coset histograms are exported from Python.
Completeness of the enumerations, the geometric reductions and the
matrix theorems themselves are outside the scope of these formal
checks.

\pagebreak

\end{document}